\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\SetSymbolFont{letters}{normal}{OML}{cmm}{m}{it}
\SetSymbolFont{letters}{bold}{OML}{cmm}{b}{it}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,52,80}
\definecolor{link}{RGB}{4,88,112}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Exact Stringy Denominators for Vector-Bundle Moduli over Curves},
  pdfauthor={Taejun Kim},
  pdfsubject={Type A vector-bundle moduli and stringy E-functions},
  pdfkeywords={vector bundles on curves, stringy E-functions, intersection cohomology, motivic integration},
  bookmarksnumbered=true
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\IE}{I\!E}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Exp}{\operatorname{Exp}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cO}{\mathcal{O}}

\title{Exact Stringy Denominators\\for Vector-Bundle Moduli over Curves}
\author{Taejun Kim}
\date{December 2026}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
For a smooth connected complex projective curve $C$ of genus $g\ge2$,
we compute Batyrev's ordinary stringy $E$-functions for semistable bundles
of rank $r\ge2$ and degree $e\in\Z$ on $C$. The coarse space $U(r,e)$
and its determinant fibre $\SU(r,L)$ have different divisor sums in
intersection Hodge polynomials but the same reduced denominator in
$\Q[u,v]$. Set $r_0=r/2$ if $g$ and $r$ are both even and $r_0=r$
otherwise. For $h=\gcd(r_0,e)$ the denominator is exactly
$\sum_{i=0}^{h-1}(uv)^i$. Each function is polynomial precisely when
$h=1$. In this case it equals the corresponding intersection Hodge polynomial.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $U(r,e)$ parametrize S-equivalence classes of semistable bundles
of rank $r$ and degree $e$ on a curve $C$ as above. For $L\in\Pic^e(C)$
write $\SU(r,L)=\det^{-1}(L)$. Both spaces are smooth for coprime
$r,e$. Otherwise, which poles survive in Batyrev's stringy
$E$-function~\cite{Bat}? At $(r,e)=(6,2)$, for instance, both functions
have a pole along $uv=-1$ in odd genus and are polynomial in even genus.

\paragraph{Earlier calculations.}
For trivial determinant in rank two, Kiem treated genus three~\cite{Kiem}
and Kiem--Li computed the stringy function by desingularization for
$g\ge3$, finding the parity effect at $uv=-1$
\cite[Theorem~6.1 and Remark~6.2]{KL}.
For varying determinant, Forey--Loeser--Wyss give a motivic inertia
formula in arbitrary rank and degree, with a canonical-measure exception
at $r=g=2$ and $e$ even \cite[\S\S4--5 and Proposition~6.1.4]{FLW}.
They evaluate it for $U(2,0)$ in genus $g\ge3$. Remark~\ref{rem:examples}
compares the two displays in \cite[v1, Corollary~6.1.5]{FLW}.

\paragraph{Contribution.}
We evaluate the inertia sum in all ranks and degrees via the relative
Hall identity of Mozgovoy--Reineke~\cite{MR}. Imposing the determinant
condition after direct sum gives a second cyclic trace. We prove that
the common denominator bound is sharp by extracting positive Laurent
coefficients at roots of unity.

Groechenig--Wyss--Ziegler use cyclic shifts and logarithms with gerbe phases
\cite[\S5.5, Lemmas~5.16--5.20 and (16)]{GWZ}. Here each rotation has
unit weight, giving Euler totients (Remark~\ref{rem:flw-limit}).
We compute the ordinary $\Est$ without the Brauer weight of
Groechenig--Sundbo~\cite[Definition~3.1]{GS}.

\paragraph{Notation.}
Write $J=\Pic^0(C)$, $t=uv$, $[a]_x=\sum_{i=0}^{a-1}x^i$
and $(\psi_a f)(u,v)=f(u^a,v^a)$. Both $E_c$ and $\IE$ use alternating
signs. For $\IE$ we use compactly supported intersection cohomology
with $\IC^0_Y$ equal to $\Q$ in degree zero on the smooth locus.

\newpage
\pdfbookmark[2]{Theorem 1.1. The two formulas and their exact denominator}{main-result}
\begin{theorem}[Stringy formulas and exact denominators]\label{thm:Ares}
Let $C$ be a smooth connected complex projective curve of genus $g\ge 2$, let
$d=g-1$, $r\ge 2$, $e\in\Z$, and $L\in\Pic^e(C)$. Set
\[
 r_0=\begin{cases}r/2 & \text{if }2\mid r\text{ and }2\mid g,\\
                  r   & \text{otherwise},\end{cases}
 \qquad h=\gcd(r_0,e)>0.
\]
For each $a\mid h$ put $k=r/a$ and $b_{r,a}=dk^2\binom{a}{2}$.
In the fixed-determinant formula take any $L_a\in\Pic^{e/a}(C)$
with $L_a^{\otimes a}\simeq L$. Use $U(1,e')=\Pic^{e'}(C)$ and
$\SU(1,L')=\mathrm{pt}$. Then the varying- and fixed-determinant
formulas are, respectively,
\begin{align}
 \Est(U(r,e)) &= \sum_{a\mid h}\frac{t^{b_{r,a}}}{[a]_t}\,
                 \psi_a\IE\bigl(U(k,e/a)\bigr), \label{eq:EstU}\\
 \Est(\SU(r,L)) &= \sum_{a\mid h}\frac{t^{b_{r,a}}}{[a]_t}\,
                   [a]_u^g[a]_v^g\,\psi_a\IE\bigl(\SU(k,L_a)\bigr). \label{eq:EstSU}
\end{align}
For each space the exact reduced denominator in $\Q[u,v]$, normalized to
have constant term $1$, is
\[
 [h]_t=\sum_{i=0}^{h-1}(uv)^i=\prod_{\substack{j\mid h\\ j>1}}\Phi_j(uv),
\]
where $\Phi_j$ is the $j$-th cyclotomic polynomial. This includes $e=0$,
when $h=r_0$. Each function is polynomial if and only if $h=1$.
This occurs precisely when $\gcd(r,e)=1$ or when $\gcd(r,e)=2$ with
$g$ even and $r/2$ odd. In these cases $\Est(X)=\IE(X)$ for both
choices of $X$.
\end{theorem}

Surjectivity of $[a]\colon J\to J$ gives the required root after choosing
a reference line bundle of degree $e/a$. Two roots differ by
$\xi\in J[a]$. Choose $T\in J$ with $T^{\otimes k}\simeq\xi$.
Tensoring by $T$ identifies $\SU(k,L_a)$ with $\SU(k,L_a\otimes\xi)$.

\paragraph{Which determinant is fixed?}
In~\eqref{eq:EstSU} only the determinant of the \emph{total} bundle
is prescribed. For example, on a sum $E_1\oplus E_2$ we impose
$\det E_1\otimes\det E_2\simeq L$, leaving $\det E_1$ free to vary.
The factor $[a]_u^g[a]_v^g$ records the resulting Jacobian directions
in the trace of an $a$-cycle. We take the fibre of the scalar-rigidified
stack over the point $L$ of the Picard \emph{variety}. Its stabilizer
at $E$ is $\Aut(E)/\Gm$. Choosing a trivialization $\det E\simeq L$
over the Picard stack gives a different inertia problem
(Remark~\ref{rem:det-conv}). The theorem concerns neither further
quotients by subgroups of $J[r]$ nor groups of types $B$, $C$ or $D$.

\paragraph{Relation to Albanese fibres.}
The divisor sums here and in~\cite{Alb} both involve Adams substitutions.
The moduli problem in~\cite{Alb} concerns pure sheaves on a principally
polarized abelian surface with Mukai vector $(0,m\Theta,0)$. Its
Albanese fibre fixes the determinant classes of both the sheaf and its
Fourier--Mukai transform. Theorem~\ref{thm:Ares} concerns bundles on a
curve with varying or fixed determinant. Its denominator
calculation is independent of the surface calculation.

\paragraph{Proof outline.}
Section~\ref{sec:glvol} counts twisted lifts of an arc by lattice
chains in the building of $\GL_m$. Face reassignment and finite
interpolation identify the constant term of this count with the
stringy integral. In Section~\ref{sec:Atype}, \eqref{eq:A1}--\eqref{eq:A4}
turn the count into a divisor sum. The Hall sign removes exactly those
divisors of $\gcd(r,e)$ that fail to divide $h$. Lemma~\ref{lem:traces}
evaluates both cyclic traces, and \S\ref{subsec:poles} proves
non-cancellation.

\section{Relative motivic volume on a smooth frame quotient}\label{sec:glvol}

Throughout this section we work over $\C$. For a variety (or constructible set)
$V$ over $\C$, write $[V]$ for its class in the Grothendieck ring
$K_0(\mathrm{Var}_\C)$ and $\LL=[\A^1]$. We use additivity on constructible
decompositions, multiplicativity for piecewise trivial fibrations and
invariance under piecewise isomorphisms. We repeatedly use the following
criterion in characteristic zero. Suppose $f\colon Y\to Z$ is given by
morphisms on finitely many locally closed pieces and induces a bijection
on $K$-points for every algebraically closed $K\supset\C$. Then $f$ is
a piecewise isomorphism. Indeed, stratify the target into irreducible
locally closed varieties and the source into disjoint irreducible
pieces over them. Over each target stratum exactly one source piece
dominates. Its geometric generic fibre has one point, so the function
field extension is purely inseparable and hence trivial. Shrinking to
a dense open makes this map an isomorphism and avoids the images of all
other pieces. Noetherian induction gives the assertion.

For a quotient stack $[P/G]$ where $G$ is a finite product of general linear
groups $\GL_{m_i}$, we define its class in the localization
$K_0(\mathrm{Var}_\C)[\LL^{-1},([\GL_k])_{k\ge 1}^{-1}]$ by $[P]/[G]$, and its
compactly supported Hodge--Deligne invariant by $E_c([P/G])=E_c(P)/E_c(G)\in\Q(u,v)$.
Because every product of general linear groups is special (every torsor is
Zariski-locally trivial), comparing two such presentations via their fibre
product shows that $[P]/[G]$ and $E_c([P/G])$ depend only on the stack.

To control convergence of arc-space cutoffs, embed $\Q(u,v)$ into the formal
Laurent series field $\Q(u,v)((w_0))$ via the substitution
\[
 \iota\colon \Q(u,v)\hookrightarrow\Q(u,v)((w_0)),\qquad
 \iota(F)(u,v,w_0)=F(u/w_0,v/w_0).
\]
This map is injective: if $A(u/w_0,v/w_0)=0$ for a polynomial $A\in\Q[u,v]$,
then the homogeneous part $A_d(u,v)$ of total degree $d$ contributes
$w_0^{-d}A_d(u,v)=0$, so $A=0$. For any variety $V$ of dimension $\dim V$,
every Hodge weight $(p,q)$ in $H^*_c(V)$ satisfies $p+q\le 2\dim V$, so
$\iota(E_c(V))\in w_0^{-2\dim V}\Q[u,v][w_0]$; consequently,
$\iota(E_c(V)\cdot t^{-r})\in w_0^{2(r-\dim V)}\Q(u,v)[[w_0]]$. In particular,
a sequence of normalized classes whose virtual dimensions $\dim V-r$ tend to
$-\infty$ converges to $0$ in the $w_0$-adic topology of $\Q(u,v)((w_0))$, and
remains convergent to $0$ after division by any fixed finite collection of
group factors $E_c(G)$ (since
$\iota(E_c(\GL_k))^{-1}\in w_0^{2k^2}\Q(u,v)[[w_0]]$).

\begin{theorem}[Frame comparison]\label{prop:glvol}
Let $\pi\colon\cX\to X$ be a good moduli morphism from a smooth irreducible
Artin stack $\cX$ to a normal Gorenstein canonical complex variety $X$ of
dimension $D$, such that $\pi$ is an isomorphism over a dense open subset of
$X$ and the generic identification of canonical line bundles extends to an
isomorphism $\pi^*\omega_X\simeq\omega_{\cX}$. Assume that $X$ admits a finite
affine open cover $\{X_\nu\}$ such that over each $X_\nu$ the morphism $\pi$ is
presented as a good quotient $[P_\nu/\GL_{m_\nu}]\to X_\nu$ of a smooth affine
scheme $P_\nu$ by $\GL_{m_\nu}$, and let $m=\max_\nu m_\nu$. Then there exists
a positive integer $M$, depending only on the charts $(P_\nu,\GL_{m_\nu})$,
such that for every constructible subset $B\subset X$, the weighted inertia sum
\[
 S_B(N):=\sum_{w} t^{-w}\,
 E_c\!\left(\Hom(B\mu_N,\cX)_{B,w}\right),\qquad t=uv,
\]
restricted to positive multiples $N=Mq$ \textup{(}$q\in\Z_{\ge 1}$\textup{)}, is
a polynomial in $N$ of degree at most $m$ with coefficients in $\Q(u,v)$, and
its constant term $\CT_N S_B(N)$ \textup{(}evaluation at $N=0$\textup{)}
satisfies
\begin{equation}\label{eq:glvol}
 \CT_N\sum_{w} t^{-w}\,
 E_c\!\left(\Hom(B\mu_N,\cX)_{B,w}\right)
 = t^{-D}\Est(X;B).
\end{equation}
The sum includes all homomorphisms into stabilizers, even those with
nontrivial kernel, over points mapping into $B$. In the tangent complex
$T_{\cX}$ we assign $\xi\mapsto\xi^i$ the weight $i/N$ for $0<i\le N$.
Thus the trivial character has weight $1$. We sum with virtual
multiplicity, subtracting the Lie algebra contribution. The result
$w$ is integral since $\pi^*\omega_X\simeq\omega_{\cX}$ gives trivial
action on $\det T_{\cX}$. On the right, $\Est(X;B)$ is Batyrev's
stringy $E$-function with each resolution stratum intersected with the
preimage of $B$.
\end{theorem}

For frame quotients the proof makes the period and degree bound explicit
in the comparison with the weighted inertia series of Forey--Loeser--Wyss
\cite[\S 4.1 and Corollary~5.1.5]{FLW}. We first compare the two
integrals at finite precision in \S\S\ref{subsec:twisted-jets}--\ref{subsec:cutoff-cov}.
The lattice count in \S\S\ref{subsec:building}--\ref{subsec:constructible}
identifies their constant terms before passage to the limit in
\S\ref{subsec:convergence}. The parameters play different roles.
\begin{itemize}[leftmargin=2em,nosep]
\item The cutoff $H$ bounds the order of a function $f$ on base arcs.
The resolution jet precision $M_4=M_4(H)$ determines feasibility for every
torsion order $N$.
\item The finer precision $b=b(H,N)$ for the change of variables may depend
on $N$. It disappears after integration over gauge cosets.
\item The period $M$ comes from the chart weights and walls alone.
We count at $N=Mq$ and interpolate in $q$ before removing the cutoff.
\end{itemize}

\subsection{Twisted jet models and gauge cosets}\label{subsec:twisted-jets}

We measure a jet by its precision. A jet of precision $b$ is a point
modulo $z^b$, so precision one records the centre. On a smooth
$n$-fold, or a smooth scheme of relative dimension $n$ over $\A^1_z$
with jets taken over the base, the cylinder specified by a constructible
set $Z$ of such jets has normalized volume $[Z]\LL^{-bn}$. This is
independent of the chosen precision, since each additional coefficient
gives a Zariski-locally trivial affine-space bundle of rank $n$ by
\'etale lifting.

Since $X$ is Gorenstein, $\omega_X$ is a line bundle. Refining the finite
affine open cover $\{X_\nu\}$ by principal opens $D(g)\subset X_\nu$ (whose
preimages $D(\pi^*g)\subset P_\nu$ remain smooth affine $\GL_{m_\nu}$-invariant
schemes) and partitioning $B$ into finitely many disjoint constructible pieces
$B_\nu\subset X_\nu$, both sides of~\eqref{eq:glvol} are additive in $B$. If
the conclusion holds on each chart with period $M_\nu$ and degree bound
$m_\nu$, then $M=\lcm_\nu M_\nu$ and $m=\max_\nu m_\nu$ work globally. We may
therefore work on a single affine chart $X$, presented as a good quotient
$\pi\colon P\to X$ of a smooth affine scheme $P$ of dimension $n=D+m^2$ by a
right action of $G=\GL_m$, with $\omega_X$ trivialized by a nowhere-vanishing
section $\eta\in H^0(X,\omega_X)$. Since $\cX$ is irreducible and $P\to[P/G]$
is a smooth $G$-torsor with connected fibres, $P$ is irreducible.

Because $\det\bigl(\Ad\colon\GL_m\to\GL(\mathfrak{gl}_m)\bigr)=1$, choosing a
basis of $\Lie G$ gives a $G$-invariant trivialization of $\det(\Lie G)^\vee$,
and hence the isomorphism $\pi^*\omega_X\simeq\omega_{[P/G]}$ pulls $\eta$ back
to a nowhere-vanishing $G$-invariant top form $\Omega\in H^0(P,\omega_P)^G$.
Over the dense open isomorphism locus $U\subset X$, the morphism $P|_U\to U$ is
a $\GL_m$-torsor, hence Zariski-locally trivial. Choosing a nonempty principal
open $X_f=D(f)\subset U$ over which the torsor trivializes gives a section
$a\colon X_f\to P_f$ identifying $X_f\times G\xrightarrow{\sim} P_f$ via
$(x,h)\mapsto a(x)h$. Since $\Omega$ is right $G$-invariant and extends the
generic canonical identification, after rescaling the basis of $\Lie G$ by a
nonzero constant, the pullback of $\Omega$ to $X_f\times G$ is
\begin{equation}\label{eq:Omega-prod}
 \Omega|_{X_f\times G} = \eta\wedge dH,\qquad
 dH = (\det h)^{-m}\bigwedge_{1\le i,j\le m} dh_{ij},
\end{equation}
which is both left- and right-$G$-invariant on $G=\GL_m$.

Fix a positive integer $N$ and an algebraically closed field $K\supset\C$.
Put $R=K[[z]]$ and $F=K((z))$, and take $s$ with $s^N=z$.
Every homomorphism
$\rho\colon\mu_N\to\GL_m$ is conjugate in $\GL_m$ to a unique diagonal
homomorphism
\[
 \rho(\xi)=\operatorname{diag}(\xi^{a_1},\dots,\xi^{a_m}),\qquad
 0\le a_1\le\cdots\le a_m<N.
\]
Let $C_\rho\subset G$ be the centralizer of $\rho$ (the block-diagonal Levi
subgroup of multiplicities of $(a_1,\dots,a_m)$, a connected product of general
linear groups), and let $Q_\rho\subset G$ be the upper block-triangular
parabolic with Levi $C_\rho$ and unipotent radical of dimension $l_0$.
Then $\Hom(B\mu_N,[P/G])$ decomposes into open-and-closed substacks as
\[
 \Hom(B\mu_N,[P/G]) \simeq
 \bigsqcup_{0\le a_1\le\cdots\le a_m<N} [P^\rho/C_\rho],
\]
and because $C_\rho$ is connected, it preserves every connected component of
the smooth fixed locus $P^\rho$. We index the tangent action on $P$ by
right translation by $\rho(\xi)$. If stabilizer arrows on a right torsor
are labelled by left multiplication, the corresponding arrow is labelled
by $\rho(\xi)^{-1}$. Inversion permutes the homomorphisms in the sum and
preserves their fixed loci and centralizers. Put
$D_\rho=\operatorname{diag}(s^{a_1},\dots,s^{a_m})\in G(\C[s,s^{-1}])$.

\begin{lemma}[Twisted Weil restriction and canonical order]\label{lem:twisted-model}
Let $W_\rho=\bigl(\Res_{\C[s]/\C[z]} P_{\C[s]}\bigr)^{\mu_N}$ be the
$\mu_N$-fixed subscheme of the Weil restriction for the action
$(\xi\cdot y)(s)=y(\xi s)\rho(\xi)^{-1}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $W_\rho\to\A^1_z$ is a smooth affine morphism of finite type of constant
relative dimension $n=\dim P$, whose $R$-points are
$W_\rho(R)=\{y\in P(K[[s]]):y(\xi s)=y(s)\rho(\xi)\}$.
\item Over $\Gm=\A^1_z\setminus\{0\}$, right untwisting
$y(s)\mapsto y(s)D_\rho^{-1}$ gives an isomorphism
$W_\rho|_{\Gm}\xrightarrow{\sim} P\times\Gm$ under which the $G$-invariant form
$\Omega$ descends to a relative top form $\Omega_\rho$ on $W_\rho|_{\Gm}$.
On the generic locus $X_f$, writing $y(s)=a(x)hD_\rho$ with $h\in G(F)$ pulls
$\Omega_\rho$ back to $\eta\wedge dH$.
\item Evaluation at $s=0$ gives a morphism $W_\rho|_{z=0}\to P^\rho$ which over
each connected component $V\subset P^\rho$ of dimension $e_0$ is an iterated
vector bundle of total rank $n-e_0$. Along the connected component of
$W_\rho|_{z=0}$ over $V$, the form $\Omega_\rho$ extends regularly with
constant $z$-order
\[
 j_\rho(V)=\frac{1}{N}\sum_{0<i<N} i\dim(T_i P|_V)\in\Z_{\ge 0},
\]
where $T_i P\subset TP|_{P^\rho}$ is the $\xi^i$-eigenspace. The normalized
volume of the cylinder with centre over $V_B=V\cap\pi^{-1}(B)$ weighted by
$\LL^{-j_\rho(V)}$ equals $[V_B]\LL^{-w(TP|_V)}$.
\item The right gauge subgroup
\[
 H_\rho=\{k\in G(F): D_\rho^{-1}kD_\rho\in G(K[[s]])\}
\]
is the preimage in $G(R)$ of $Q_\rho\subset G(K)$ under reduction modulo $z$.
Its Haar volume $[Q_\rho]\LL^{-m^2}$ equals $[C_\rho]\LL^{-w(\Lie G)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\C[s]$ is finite free of rank $N$ over $\C[z]$ and $P$ is smooth
affine, $\Res_{\C[s]/\C[z]}P_{\C[s]}$ is smooth affine over $\A^1_z$. Because
$\mu_N$ is finite linearly reductive in characteristic zero, averaging
infinitesimal lifts over $\mu_N$ shows that the fixed locus $W_\rho$ is smooth
affine over $\A^1_z$. The description of $W_\rho(R)$ is immediate from the
adjunction of Weil restriction.

(ii) Over $\C[z,z^{-1}]$, the extension $\C[s,s^{-1}]/\C[z,z^{-1}]$ is
$\mu_N$-Galois and $D_\rho(\xi s)=\rho(\xi)D_\rho(s)$, so
$y(s)\mapsto y(s)D_\rho^{-1}$ identifies $W_\rho|_{\Gm}$ with $P\times\Gm$.
Because $\Omega$ is right $G$-invariant and $D_\rho$ is constant for relative
differentials over $\C[s,s^{-1}]$, we have $R_{D_\rho^{-1}}^*\Omega=\Omega$.
Hence $\Omega_\rho$ agrees with the pullback of $\Omega$ to $W_\rho|_{\Gm}$ via
$y(s)$, and on $y=a(x)hD_\rho$ (where $x=\pi(y)\in X(R)$ by $G$-invariance of
$\pi$, and $h\in G(K((s)))^{\mu_N}=G(F)$) equation~\eqref{eq:Omega-prod} gives
$\Omega_\rho=\eta\wedge dH$.

(iii) Let $W_{\rho,r}=\bigl(\Res_{(\C[s]/(s^r))/\C}P\bigr)^{\mu_N}$ for
$1\le r\le N$, so $W_{\rho,1}=P^\rho$ and $W_{\rho,N}=W_\rho|_{z=0}$. Lifting a
$\mu_N$-equivariant map from $\C[s]/(s^r)$ to $\C[s]/(s^{r+1})$ is an affine
torsor under the pullback of the vector bundle $T_r P$ (the $\xi^r$-eigenspace
of $TP|_{P^\rho}$), which is globally trivial as a torsor because $W_{\rho,r}$
is affine, hence isomorphic to the total space of the pullback of $T_r P$ (a
Zariski-locally trivial affine bundle). Over a
connected component $V\subset P^\rho$ of dimension $e_0$, the fibre of
$W_\rho|_{z=0}\to P^\rho$ is therefore an affine space of dimension
$\sum_{r=1}^{N-1}\dim(T_r P|_V)=n-e_0$, so $W_\rho$ has relative dimension
$e_0+(n-e_0)=n$ over $\A^1_z$. Near any $p_0\in V$, choose $\mu_N$-equivariant
\'etale coordinates $x_1,\dots,x_n$ on $P$ with
$x_k(p\cdot\rho(\xi))=\xi^{i_k}x_k(p)$, $0\le i_k<N$. Then $x_k(s)=s^{i_k}\tilde x_k(z)$ with $\tilde x_k\in R$, and
\[
 \bigwedge_{k=1}^n dx_k = s^{\sum_{k=1}^n i_k}\bigwedge_{k=1}^n d\tilde x_k
 = z^{j_\rho(V)}\bigwedge_{k=1}^n d\tilde x_k.
\]
Here $j_\rho(V)\in\Z_{\ge 0}$ because $\Omega$ is $\mu_N$-invariant, so
$\sum i_k\equiv 0\pmod N$. Since $\Omega_\rho$ is nowhere vanishing over
$z\ne 0$ and the component of $W_\rho|_{z=0}$ over $V$ is irreducible, its
$z$-order is identically $j_\rho(V)$. The cylinder with centre in
$(W_\rho|_{z=0})|_{V_B}$ has normalized volume
$[(W_\rho|_{z=0})|_{V_B}]\LL^{-n}=[V_B]\LL^{-e_0}$; multiplying by
$\LL^{-j_\rho(V)}$ gives $[V_B]\LL^{-e_0-j_\rho(V)}=[V_B]\LL^{-w(TP|_V)}$,
since each of the $e_0$ trivial characters ($i=N$) has weight $1$.

(iv) The $(i,j)$-entry of $D_\rho^{-1}kD_\rho$ is $s^{a_j-a_i}k_{ij}$, whose
$s$-valuation is $N\ord_z(k_{ij})+a_j-a_i$. Since $-N<a_j-a_i<N$, this is
nonnegative for all $i,j$ together with $\det k\in K[[s]]^\times\cap F=R^\times$
if and only if $k\in G(R)$ and $k_{ij}\in zR$ whenever $a_j<a_i$, i.e.\
$k\bmod z\in Q_\rho$. As $Q_\rho\simeq C_\rho\ltimes U_\rho$ with
$\dim U_\rho=l_0$ and $\dim C_\rho=m^2-2l_0$, we have
$[Q_\rho]\LL^{-m^2}=[C_\rho]\LL^{-(m^2-l_0)}$. Under $\Ad(\rho)$, the
$\dim C_\rho$ diagonal-block entries have trivial character (weight $1$) and
the $l_0$ off-diagonal pairs $(i,j),(j,i)$ have opposite nontrivial characters
whose weights sum to $1$, so $w(\Lie G)=(m^2-2l_0)+l_0=m^2-l_0$.
\end{proof}

Note that $\pi\colon P\to X$ induces a morphism $\pi_\rho\colon W_\rho\to X_{\A^1_z}$
sending $y(s)\mapsto\pi(y(s))$, so $x(0)=\pi(y(0))\in B$ coincides with
$y(0)\in P^\rho_B=P^\rho\cap\pi^{-1}(B)$, and $f_\rho:=f\circ\pi_\rho$ is a
nonzero regular function on $W_\rho$. Dividing the volume in
Lemma~\ref{lem:twisted-model}(iii) by the gauge volume
$[C_\rho]\LL^{-w(\Lie G)}$ and summing over $\rho$ and the components $V$ of
$P^\rho$ yields precisely the weighted inertia sum
$\sum_w \LL^{-w}[\Hom(B\mu_N,[P/G])_{B,w}]$.

\subsection{Cutoff and finite-jet change of variables}\label{subsec:cutoff-cov}

Choose a log resolution $\sigma\colon\widetilde X\to X$ of the pair $(X,V(f))$
that is an isomorphism over $X_f$ (possible in characteristic zero since
$X_f\subset X^{\mathrm{sm}}$), so $\sigma^{-1}(V(f))=\sum_{r=1}^s m_r E_r$ is
a simple normal crossings divisor with $m_r\ge 1$. Since $X$ is Gorenstein
canonical and $\sigma$ is an isomorphism over $X_f$, the divisor of
$\sigma^*\eta$ is effective and supported on $\sigma^{-1}(V(f))$, say
$\operatorname{div}(\sigma^*\eta)=\sum_{r=1}^s a_r E_r$ with $a_r\in\Z_{\ge 0}$.

Fix an integer cutoff $H\ge 0$ and restrict to arcs with
$\ord_z f(x)\le H$. By the valuative criterion of properness, every arc
$x\in X(R)$ with $\ord_z f(x)\le H$ lifts uniquely to $\tilde x\in\widetilde X(R)$.
On $\ord_z f(\sigma(\tilde x))\le H$ we have the uniform bound
\begin{equation}\label{eq:eta-bound}
 0\le \ord_z(\sigma^*\eta)(\tilde x)
 = \sum_{r=1}^s a_r\ord_z(E_r(\tilde x))
 \le H\max\bigl(\{0\}\cup\{a_r/m_r:1\le r\le s\}\bigr).
\end{equation}
On $P_f\simeq X_f\times G$, the matrix entries of $\tilde h=hD_\rho$ and
$\tilde h^{-1}=D_\rho^{-1}h^{-1}$ are regular functions on $P_f$, hence of the
form $g_{ij}(y)/f(x)^{d_0}$ for $g_{ij}\in\cO(P)$ and a fixed $d_0\in\Z_{\ge 0}$
independent of $N$ and $H$. For any $y=a(x)hD_\rho\in W_\rho(R)$ with
$\ord_z f(x)\le H$, every entry satisfies
$N\ord_z(h_{ij})+a_j=\ord_s(g_{ij}(y))-d_0 N\ord_z f(x)\ge -d_0 N H$. Since
$0\le a_j<N$ and $\ord_z(h_{ij})\in\Z$, this implies $\ord_z(h_{ij})\ge -d_0 H$;
similarly $N\ord_z((h^{-1})_{ij})-a_i\ge -d_0 N H$ implies
$\ord_z((h^{-1})_{ij})\ge -d_0 H$. Put $b_H:=d_0 H$ (independent of $N$) and
rescale $h':=z^{b_H}h\in M_m(R)$. Then $z^{b_H}h^{-1}\in M_m(R)$ as well, so
$0\le\ord_z(\det h')\le 2mb_H$.

For any smooth $\C$-scheme $Y$ (or smooth $\A^1_z$-scheme $W_\rho$), write
$\cL_{b-1}(Y)$ for its scheme of jets modulo $z^b$.

\begin{lemma}[Finite-jet change of variables]\label{lem:cov}
Fix $H\ge 0$, $N\ge 1$, and $\rho$. Let $\mathcal{B}_{H,N,\rho}\subset W_\rho(R)$
be the set of arcs $y$ with $\pi(y(0))\in B$ and $\ord_z f_\rho(y)\le H$, and
let $\mathcal{A}_{H,N,\rho}\subset\widetilde X(R)\times M_m(R)$ be the set of
pairs $(\tilde x,h')$ with $\sigma(\tilde x(0))\in B$,
$\ord_z f(\sigma(\tilde x))\le H$, $z^{b_H}h^{-1}\in M_m(R)$ for
$h=z^{-b_H}h'$, and $a(\sigma(\tilde x))hD_\rho\in W_\rho(R)$.
Then both sets are cylindrical at finite jet levels, and for every sufficiently
large integer $b=b(H,N)$, in $K_0(\mathrm{Var}_\C)[\LL^{-1}]$ the weighted
motivic volume of $\mathcal{B}_{H,N,\rho}$ \textup{(}with $\LL^{-j_\rho(V)}$
on the component of $W_\rho|_{z=0}$ over each connected component $V$ of
$P^\rho$\textup{)} equals
\begin{equation}\label{eq:cov}
 \sum_{k,\Delta}
 \bigl[\mathcal{A}^{(b)}_{H,N,\rho,k,\Delta}\bigr]\,
 \LL^{-bD-k}\,\LL^{m\Delta-b_2 m^2},
\end{equation}
where $b_2=b-b_H$, and $\mathcal{A}^{(b)}_{H,N,\rho,k,\Delta}\subset\cL_{b-1}(\widetilde X)\times\cL_{b-1}(M_m)$
is the constructible locus of $b$-jets of pairs in $\mathcal{A}_{H,N,\rho}$
with $\ord_z(\sigma^*\eta)=k$ and $\Delta=\ord_z(\det h)=\ord_z(\det h')-mb_H$.
\end{lemma}

\begin{proof}
Cover $\widetilde X$ by finitely many affine opens $U_\beta$ admitting \'etale
morphisms $U_\beta\to\A^D$ and partition $\sigma^{-1}(B)$ into disjoint
locally closed subsets $B'_\beta\subset U_\beta$. Cover $W_\rho$ by finitely
many principal opens $V_\alpha=D(g_\alpha)$ admitting \'etale $\A^1_z$-morphisms
$\psi_\alpha\colon V_\alpha\to\A^n_{\A^1_z}$ ($n=D+m^2$), and partition
$W_\rho|_{z=0}$ into disjoint locally closed subsets
$Z_\alpha\subset(V_\alpha)_{z=0}$, each lying over a single connected component
$V(\alpha)$ of $P^\rho$ (so $j_\rho(\alpha):=j_\rho(V(\alpha))$ is constant on
$Z_\alpha$).

Consider the rational map $F_0(\tilde x,h')=a(\sigma(\tilde x))z^{-b_H}h'D_\rho$
into $W_\rho$. Testing membership of $F_0(\tilde x,h')$ in $W_\rho(R)$ (i.e.\
integrality of finitely many generators of $\cO(P)$ evaluated at
$a(\sigma(\tilde x))z^{-b_H}h'D_\rho$, whose denominators are bounded powers of
$f(\sigma(\tilde x))$, $\det h'$, and $z$, with
$0\le\ord_z(\det h')\le 2mb_H$), as well as $F_0(\tilde x,h')(0)\in Z_\alpha$,
$\ord_z f(\sigma(\tilde x))\le H$, $\ord_z(\sigma^*\eta)=k$, and
$\ord_z(\det h')=\Delta+mb_H$, depends only on a finite jet of $(\tilde x,h')$.
On a pair $(\beta,\alpha)$ with $(\tilde x,h')$ landing in $V_\alpha(R)$,
we have $\ord_z f(\sigma(\tilde x))\le H$, $0\le\ord_z(\det h')\le 2mb_H$, and
$\ord_z g_\alpha(F_0(\tilde x,h'))=0$. The coordinates of $\psi_\alpha\circ F_0$
are rational functions on $U_\beta\times M_m\times\A^1_z$ with denominators
powers of $f\circ\sigma$, $\det h'$, $z$, and $g_\alpha\circ F_0$. By unique
formal \'etale lifting of $\tilde x+\delta$ to $U_\beta(R[[\delta]])$, every
regular numerator and cleared denominator expands as a power series in
$R[[\delta]]$ in the \'etale coordinates on $U_\beta\times M_m$; expanding the
denominators by geometric series then shows that the Taylor expansion of
$\psi_\alpha\circ F_0$ at any such point $p=(\tilde x,h')$ has degree-$d'$
coefficients of $z$-valuation at least $-c_1(d'+1)$ for a constant $c_1$
depending only on $H,N$ and the fixed finite charts.

By Lemma~\ref{lem:twisted-model}(ii)--(iii), the form identity
$F_0^*\Omega_\rho=\sigma^*\eta\wedge dH$ with
$dH=(\det h')^{-m}\bigwedge dh'_{ij}$ shows that the Jacobian determinant
satisfies
\begin{equation}\label{eq:jac-id}
 j:=\ord_z(\det dF_{0,p}) = k - m\ord_z(\det h') - j_\rho(\alpha).
\end{equation}
By~\eqref{eq:eta-bound} and $0\le\ord_z(\det h')\le 2mb_H$, $j$ is uniformly
bounded above and below. Put $c_0=2c_1$. The degree-one Taylor bound gives
valuation at least $-c_0$ for the entries of $dF_{0,p}$, so Cramer's rule
gives a uniform lower bound
$\ord_z((dF_{0,p})^{-1})\ge -c_2$ for some $c_2\in\Z_{\ge0}$.
Choose $b>\max(c_0, 3c_1+c_2+1)$ (and large
enough for all cylindrical tests) and set $b':=b+c_2$. On any source ball
$p+z^b R^n$, the nonlinear remainder $R_p(\delta)=F_0(p+\delta)-F_0(p)-dF_{0,p}(\delta)$
satisfies $\ord_z((dF_{0,p})^{-1}(R_p(\delta)-R_p(\delta')))\ge\ord_z(\delta-\delta')+1$,
so $z$-adic contraction gives
\[
 F_0(p+z^b R^n) = F_0(p) + dF_{0,p}(z^b R^n),
\]
with $z^{b'}R^n\subset dF_{0,p}(z^b R^n)\subset z R^n$. By Smith normal form
over $R$, the finite-dimensional $K$-vector space
$dF_{0,p}(z^b R^n)/z^{b'}R^n\subset(R/z^{b'}R)^n$ has dimension $(b'-b)n-j$
(valid for either sign of $j$, since every elementary divisor $d_i$ satisfies
$-c_0\le d_i\le c_2$, hence $1\le b+d_i\le b'$).
Lift each source jet $\bar p$ by setting higher \'etale coordinate
coefficients to zero. We retain the target centre in $Z_\alpha$ along
with its coordinate jet, so formal \'etaleness determines the target
jet uniquely even if $\psi_\alpha$ has several sheets. The centre
and the affine image modulo $z^{b'}$ vary constructibly with $\bar p$.
Indeed the denominator bounds above reduce both $F_0$ and its
differential to finite jet calculations. Gaussian elimination on
constant-rank pieces gives a piecewise trivial affine bundle of rank
$(b'-b)n-j$. The image balls are disjoint for
distinct source $b$-jets because $F_0$ is injective on $\mathcal{A}_{H,N,\rho}$
(recovering $x=\pi(y)$, hence $\tilde x$ by properness of $\sigma$, hence
$h$ in the torsor trivialization). Since each image ball is a union of
entire congruence classes modulo $z^{b'}$, the images remain disjoint
after truncation.

Therefore, on the stratum $\mathcal{A}^{(b)}_{\beta,\alpha,k,\Delta}$ of
$b$-jets in $U_\beta\times M_m$ landing in $Z_\alpha$ with fixed $(k,\Delta)$,
the target $b'$-jet image $\mathcal{B}^{(b')}_{\beta,\alpha,k,\Delta}$ satisfies
\[
 \bigl[\mathcal{B}^{(b')}_{\beta,\alpha,k,\Delta}\bigr]\LL^{-b'n-j_\rho(\alpha)}
 = \bigl[\mathcal{A}^{(b)}_{\beta,\alpha,k,\Delta}\bigr]\LL^{-bn-j-j_\rho(\alpha)}
 = \bigl[\mathcal{A}^{(b)}_{\beta,\alpha,k,\Delta}\bigr]
   \LL^{-bD-k}\,\LL^{-bm^2+m\ord_z(\det h')},
\]
where the last equality uses~\eqref{eq:jac-id} and $n=D+m^2$. Since
$\ord_z(\det h')=\Delta+mb_H$ and $b=b_2+b_H$, we have
$-bm^2+m\ord_z(\det h')=m\Delta-b_2m^2$, which is independent of $\alpha$.
Summing first over all target strata $\alpha$ (and then over $\beta$) cancels
$j_\rho(\alpha)$ and reassembles $\bigsqcup_{\beta,\alpha}\mathcal{A}^{(b)}_{\beta,\alpha,k,\Delta}$
into the full $H_\rho$-invariant source locus $\mathcal{A}^{(b)}_{H,N,\rho,k,\Delta}$,
yielding~\eqref{eq:cov}.
\end{proof}

\subsection{Additive norms, feasibility, and closest projection}\label{subsec:building}

To integrate out the matrix variable $h$ in~\eqref{eq:cov} uniformly across
$N$, we work in the Bruhat--Tits building $\mathcal{B}(\GL_m,F)$ of additive
norms on $F^m$. Given an $F$-basis $h=(h_1,\dots,h_m)\in\GL_m(F)$ and
$q=(q_1,\dots,q_m)\in\R^m$, define the split additive norm
\[
 \alpha_{h,q}(hv) = \min_{1\le i\le m}\bigl(\ord_z(v_i)-q_i\bigr),
 \qquad v=(v_1,\dots,v_m)^{\mathsf{T}}\in F^m.
\]
Here $\alpha_{h,q}(h_i)=-q_i$. A fixed basis $h$ defines an \emph{apartment}
$\mathcal{A}_h\simeq\R^m$ in $\mathcal{B}(\GL_m,F)$. For any norm $\alpha$ and
$t\in\R$, let $\Lambda_t(\alpha)=\{u\in F^m:\alpha(u)\ge t\}$; these $R$-lattices
satisfy $\Lambda_{t+1}(\alpha)=z\Lambda_t(\alpha)$. The standard lattice
$\Lambda_{\mathrm{std}}=R^m$ corresponds to the norm $\alpha_0=\alpha_{I,0}$.

\begin{lemma}[Simultaneous splitting, intrinsic segments, and lattice chains]\label{lem:building}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Any two norms $\alpha_1,\alpha_2\in\mathcal{B}(\GL_m,F)$ admit a
simultaneous splitting basis.
\item Linear interpolation $(1-s)\alpha_1+s\alpha_2$ \textup{(}$s\in[0,1]$\textup{)}
in a simultaneous apartment is independent of the choice of simultaneous
splitting basis.
\item The affine hyperplanes $q_i\in\Z$ and $q_i-q_j\in\Z$ triangulate every
apartment compatibly. The closed $d$-simplices \textup{(}$0\le d\le m$\textup{)}
correspond canonically and bijectively to strict chains of $R$-lattices
\[
 \Lambda_0\supsetneq\Lambda_1\supsetneq\cdots\supsetneq\Lambda_d\supseteq z\Lambda_0.
\]
For any norm $\alpha$, the vertices of its unique carrier simplex
\textup{(}containing $\alpha$ in its relative interior\textup{)} are the
distinct lattices $\{\Lambda_t(\alpha):t\in(-1,0]\}$ ordered by inclusion, and
the $j$-th barycentric coordinate $\lambda_j$ is the length of
$\{t\in(-1,0]:\Lambda_t(\alpha)=\Lambda_j\}$.
\item Each simplex is unimodular in its affine span: in an adapted basis of
$\Lambda_0$, the consecutive vertex differences are indicator vectors of
disjoint nonempty blocks, so a point $q=\sum_{j=0}^d\lambda_j w^{(j)}$ lies in
$\frac{1}{N}\Z^m$ if and only if $N\lambda_j\in\Z$ for all $j$. Any two
simplices lie in a common apartment.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Suppose $e_1,\dots,e_m$ splits $\alpha_1$ with norm values
$b_i=\alpha_1(e_i)$, and $f_1,\dots,f_m$ splits $\alpha_2$ with norm values
$c_j=\alpha_2(f_j)$. Write $e_i=\sum_{j=1}^m A_{ji}f_j$ with $A\in\GL_m(F)$, and
choose a pivot $(j_0,i_0)$ minimizing $\ord_z(A_{ji})+c_j-b_i$. For each
$i\ne i_0$, setting $e'_i=e_i-(A_{j_0 i}/A_{j_0 i_0})e_{i_0}$ preserves the
splitting of $\alpha_1$ with the same values $b_i$, because
$\ord_z(A_{j_0 i}/A_{j_0 i_0})+b_{i_0}\ge b_i$ by minimality at $(j_0,i_0)$.
Likewise, replacing $f_{j_0}$ by
$f'_{j_0}=f_{j_0}+\sum_{j\ne j_0}(A_{j i_0}/A_{j_0 i_0})f_j$ preserves the
splitting of $\alpha_2$ with the same values $c_j$, because
$\ord_z(A_{j i_0}/A_{j_0 i_0})+c_j\ge c_{j_0}$. This clears row $j_0$ and
column $i_0$; induction on $m$ diagonalizes $A$, giving a common splitting
basis.

(ii) Suppose $e_1,\dots,e_m$ splits $\alpha_0,\alpha_1$ with exponents
$q^{(0)},q^{(1)}$ and $f_1,\dots,f_m$ splits $\alpha_0,\alpha_1$ with exponents
$r^{(0)},r^{(1)}$, with $e_i=\sum_j A_{ji}f_j$. Equality of norms at each
endpoint $u\in\{0,1\}$ is equivalent to the entry inequalities
\[
 \ord_z(A_{ji})\ge r^{(u)}_j - q^{(u)}_i\qquad\text{and}\qquad
 \ord_z((A^{-1})_{ij})\ge q^{(u)}_i - r^{(u)}_j \qquad (\forall\,i,j).
\]
Taking the $(1-s,s)$ convex combination shows that the same inequalities hold
for $q^{(s)}=(1-s)q^{(0)}+sq^{(1)}$ and $r^{(s)}=(1-s)r^{(0)}+sr^{(1)}$, which
directly implies $\alpha_{e,q^{(s)}}=\alpha_{f,r^{(s)}}$.

(iii)--(iv) For $\alpha=\alpha_{h,q}$, write $q_i=k_i+r_i$ with $k_i\in\Z$ and
$r_i\in[0,1)$. Replace $h_i$ by $z^{k_i}h_i$, keeping the name $h_i$.
The new exponents are $r_i$. List their distinct values as
$0\le\gamma_0<\gamma_1<\cdots<\gamma_c<1$ and put
$I_\ell=\{i:r_i=\gamma_\ell\}$. For $t\in(-1,0]$,
$\Lambda_t(\alpha)=\bigoplus_i z^{\lceil r_i+t\rceil}Rh_i$ jumps at the points
$-1<-\gamma_c<\cdots<-\gamma_0\le 0$. Thus the distinct lattices for
$t\in(-1,0]$, indexed in chain order starting just above $-1$, are
$\Lambda_0=hR^m$,
$\Lambda_1=\bigoplus_{i\notin I_c}Rh_i\oplus\bigoplus_{i\in I_c}zRh_i$, \dots,
$\Lambda_c=\bigoplus_{i\in I_0}Rh_i\oplus\bigoplus_{i\notin I_0}zRh_i$, and
additionally $\Lambda_{c+1}=z\Lambda_0$ if and only if $\gamma_0>0$.
The filtration value at $t=0$ is the last lattice of this chain. The
vertex vectors in the rescaled basis are $w^{(0)}=0$,
$w^{(1)}=\mathbf{1}_{I_c}$, $w^{(2)}=\mathbf{1}_{I_{c-1}\cup I_c}$, \dots, so
consecutive differences are indicator vectors of disjoint nonempty blocks,
proving unimodularity, and the subinterval lengths are
$\lambda_0=1-\gamma_c$, $\lambda_1=\gamma_c-\gamma_{c-1}$, \dots,
$\lambda_c=\gamma_1-\gamma_0$ (plus $\lambda_{c+1}=\gamma_0$ if $\gamma_0>0$),
giving $r=\sum\lambda_j w^{(j)}$. Conversely, any chain
$\Lambda_0\supsetneq\cdots\supsetneq\Lambda_d\supseteq z\Lambda_0$ is split
by any $R$-basis of $\Lambda_0$ adapted to the flag
$\Lambda_j/z\Lambda_0\subset\Lambda_0/z\Lambda_0$. Because a basis splitting an
interior point of a simplex splits every lattice in its filtration, it splits
all vertices of the closed simplex; applying (i) to interior points of two
simplices places both in a common apartment.
\end{proof}

Choose a $G$-equivariant closed embedding $P\hookrightarrow V$ into a
finite-dimensional right $G$-representation $V$ (using a finite-dimensional
$G$-invariant generating subspace of $\cO(P)$). Decompose $V$ into weight
spaces for the diagonal torus $T\subset\GL_m$, giving a finite set
$\mathcal{W}$ of weight coordinates $v_\chi$ ($v_\chi(p\cdot\operatorname{diag}(t_i))=t^\chi v_\chi(p)$).
For a base arc $x\in X(R)$ with $\ord_z f(x)\le H$, call a norm
$\alpha=\alpha_{h,q}\in\mathcal{B}(\GL_m,F)$ \emph{feasible} for $x$ if
\begin{equation}\label{eq:feas}
 \ord_z v_\chi(a(x)h) + \langle\chi,q\rangle \ge 0
 \qquad\text{for all }\chi\in\mathcal{W}.
\end{equation}
Write $\cF(x)\subset\mathcal{B}(\GL_m,F)$ for the set of feasible norms.

For rational $q=a/N$, feasibility is equivalent to
$a(x)h\operatorname{diag}(s^{a_i})\in V(K[[s]])\cap P(K((s)))=P(K[[s]])$,
which depends only on the unit lattice $h\operatorname{diag}(s^{a_i})K[[s]]^m$
(hence only on $\alpha$, independent of the splitting basis $h$). For real $q$,
if $\alpha_{h,q}=\alpha_{h',q'}$ with $h'=hA$ and $(h,q)$ satisfies~\eqref{eq:feas},
then the set of pairs $(r,r')\in\R^m\times\R^m$ satisfying both the overlap
inequalities $\ord_z(A_{ij})\ge r_i-r'_j$, $\ord_z((A^{-1})_{ji})\ge r'_j-r_i$
and the $h$-feasibility inequalities $\ord_z v_\chi(a(x)h)+\langle\chi,r\rangle\ge 0$
is a nonempty rational polyhedron containing $(q,q')$. Approximating $(q,q')$
by rational points $(q^{(n)},q'^{(n)})$ inside this intersection, the rational
case shows that $(h',q'^{(n)})$ is feasible for all $n$, and letting
$n\to\infty$ proves that $(h',q')$ is feasible. Thus $\cF(x)$ is well-defined,
closed, and convex in every apartment.

Moreover, $\cF(x)$ is uniformly bounded around $\Lambda_{\mathrm{std}}$.
Indeed, choose $h\in\GL_m(R)$ splitting $\Lambda_{\mathrm{std}}$ and
$\alpha=\alpha_{h,q}\in\cF(x)$. If $q=a/N\in\Q^m$, then
$y=a(x)h\operatorname{diag}(s^{a_i})\in P(K[[s]])$ implies that all entries of
$h\operatorname{diag}(s^{a_i})$ and $\operatorname{diag}(s^{-a_i})h^{-1}$ have
$z$-valuation at least $-d_0 H=-b_H$. Since $h,h^{-1}\in\GL_m(R)$, every column
of $h$ and every row of $h^{-1}$ has minimum valuation $0$, forcing
$-b_H\le q_i\le b_H$ for all $i$. By rational density in the feasibility
polyhedron of $\mathcal{A}_h$, the same bound $-b_H\le q_i\le b_H$ holds for
every real feasible point. Setting $b_1:=b_H+1$, every simplex $\tau$ meeting
$\cF(x)$ has all its vertices in $[-b_1,b_1]^m$ in a joint basis with
$\Lambda_{\mathrm{std}}$, so every lattice $\Lambda$ of $\tau$ satisfies
\begin{equation}\label{eq:sandwich}
 z^{b_1}R^m \subseteq \Lambda \subseteq z^{-b_1}R^m.
\end{equation}

\begin{lemma}[Existence, uniqueness, and rationality of the closest feasible point]\label{lem:closest}
For every algebraically closed field $K\supset\C$ and every arc $x\in X(R)$
with $\ord_z f(x)\le H$, the feasible set $\cF(x)$ is nonempty and contains a
unique point $p=p(x)$ minimizing the squared distance
$d^2(\Lambda_{\mathrm{std}},\alpha)=\sum_{i=1}^m\beta_i^2$, where
$\beta_1\le\cdots\le\beta_m$ are the sorted exponents of $\alpha$ in a joint
$R$-basis with $\Lambda_{\mathrm{std}}$. Furthermore, $p(x)$ is a rational norm
whose carrier simplex satisfies~\eqref{eq:sandwich}.
\end{lemma}

\begin{proof}
\emph{Step 1: Uniqueness.} For any $\alpha=\alpha_{h,q}$, we claim that the
sorted relative exponents $\beta_1\le\cdots\le\beta_m$ satisfy
\begin{equation}\label{eq:elem-div}
 \sum_{i=1}^j \beta_i = \min_{|I|=|J|=j}
 \left(\ord_z\det h_{I,J}+\sum_{i\in J} q_i\right),
 \qquad 1\le j\le m.
\end{equation}
When $q\in\frac{1}{N}\Z^m$, writing
$h\operatorname{diag}(s^{Nq_i})=U\operatorname{diag}(s^{N\beta_i})V$ with
$U\in\GL_m(R)$ and $V\in\GL_m(K[[s]])$ gives~\eqref{eq:elem-div} by the
elementary divisor formula over $K[[s]]$. For real $q$, choose $U\in\GL_m(R)$
with $\alpha_{U,\beta}=\alpha_{h,q}$; approximating $(\beta,q)$ by rational
pairs in the overlap polyhedron for $U^{-1}h$ gives~\eqref{eq:elem-div} by
continuity.

Suppose $\alpha^{(0)},\alpha^{(1)}\in\cF(x)$ achieve the same minimum $d^2$.
In a simultaneous basis $h$ with exponents $q^{(0)},q^{(1)}$, the segment
$q(s)=(1-s)q^{(0)}+sq^{(1)}$ ($s\in[0,1]$) stays in $\cF(x)$. By concavity of
the right-hand side of~\eqref{eq:elem-div} (and linearity at $j=m$), the sorted
vector $\beta(s)$ is majorized by $(1-s)\beta(0)+s\beta(1)$. Strict convexity
of $u\mapsto u^2$ gives
\[
 \sum_{i=1}^m\beta_i(s)^2
 \le \sum_{i=1}^m\bigl((1-s)\beta_i(0)+s\beta_i(1)\bigr)^2
 \le (1-s)\sum_{i=1}^m\beta_i(0)^2 + s\sum_{i=1}^m\beta_i(1)^2 = d^2.
\]
Minimality forces equality throughout, so $\beta(0)=\beta(1)$ and $\beta(s)$ is
constant on $[0,1]$. By Lemma~\ref{lem:building}(iii) the filtration
jumps modulo one, counted with the dimensions of the successive
lattice quotients, form the same multiset in either basis,
\[
 \{-q_i(s)\bmod 1\}_i=\{-\beta_i(s)\bmod 1\}_i.
\]
The right side is fixed and finite. Each continuous function $q_i(s)$
therefore takes values in a discrete subset of $\R$ and is constant.
Thus $\alpha^{(0)}=\alpha^{(1)}$.

\emph{Step 2: Existence and rationality if $\cF(x)\ne\emptyset$.}
Let $\tau$ be any simplex meeting $\cF(x)$. By Lemma~\ref{lem:building}(iv),
choose $h\in\GL_m(R)$ splitting $\Lambda_{\mathrm{std}}$ and $\tau$, so the
vertices of $\tau$ are integer vectors
$w^{(0)}\le\cdots\le w^{(d)}\le w^{(0)}+(1,\dots,1)$ in $[-b_1,b_1]^m$. On
$\tau$, any point $q=\sum_{j=0}^d\lambda_j w^{(j)}$ has squared distance
$Q(\lambda)=\|\sum_{j=0}^d\lambda_j w^{(j)}\|_2^2$, a strictly convex integer
quadratic form on the affine simplex $\Delta^d$. Put
$M_0:=b_1\max_{\chi\in\mathcal{W}}\sum_{i=1}^m|\chi_i|$. Since
$|\langle\chi,q\rangle|\le M_0$ on $\tau$, replacing $\ord_z v_\chi(a(x)h)$ by
the truncated offset $c_\chi:=\min(\ord_z v_\chi(a(x)h),M_0)$ does not change
the feasible polytope $C_\tau=\cF(x)\cap\tau\subset\Delta^d$. Because
$h\in\GL_m(R)$ and $\ord_z f(x)\le H$, every $c_\chi$ is bounded below by a
fixed integer $-M_1$ depending only on $H$ and $\mathcal{W}$. Hence only
finitely many pairs $(w,c)$ occur across all simplices $\tau$ and all arcs $x$.
Each nonempty compact rational polytope $C_\tau$ has a unique minimizer
$\lambda^*$ of $Q$; letting $F$ be the face of $C_\tau$ containing $\lambda^*$
in its relative interior, $\lambda^*$ is the unique unconstrained minimizer of
the rational positive-definite form $Q$ on the rational affine span $\aff(F)$,
so $\lambda^*\in\Q^{d+1}$. Since the attained minimum values $Q(\lambda^*)$
form a finite subset of $\Q_{\ge 0}$, the global minimum over $\cF(x)$ is
attained at a rational point $p\in\cF(x)$ even though $K$ is infinite.

\emph{Step 3: Nonemptiness of $\cF(x)$.}
Set $A:=(\cO(P)\otimes_{\cO(X)}R)/(z\text{-torsion})$. Since $A$ is
$z$-torsion-free, $A\hookrightarrow A[z^{-1}]\simeq F[\GL_m]$, so $A$ is a
finitely generated $R$-algebra and a domain. The Reynolds operator
$\cO(P)\to\cO(X)=\cO(P)^G$ base-changes to an $R$-linear retraction
$A\to R$, which shows $zA\ne A$. By the Nullstellensatz, $A/zA$ has a maximal
ideal $\mathfrak{m}/zA$ with $A/\mathfrak{m}=K$. Since $A_{\mathfrak{m}}$ is a
Noetherian local domain of dimension $n_0\ge 1$ and $z\in\mathfrak{m}\setminus\{0\}$,
we may extend $z$ to a system of parameters $(z,t_2,\dots,t_{n_0})$ of
$A_{\mathfrak{m}}$. Passing to the completion $\widehat A_{\mathfrak{m}}$ and
setting $B:=\widehat A_{\mathfrak{m}}/(t_2,\dots,t_{n_0})$, Krull's height
theorem gives $\dim B\ge 1$, while $B/(z)$ is Artinian so $\dim B=1$. Choosing
a minimal prime $\mathfrak{p}\subset B$ with $\dim(B/\mathfrak{p})=1$, the
quotient $B_0=B/\mathfrak{p}$ is a one-dimensional complete local domain with
residue field $K$ and $(z)$ primary to $\mathfrak{m}_{B_0}$, hence a finitely
generated $R$-module. Since $\operatorname{char} F=0$, the integral closure
$\widetilde B_0$ of $R$ in $\operatorname{Frac}(B_0)$ is a finite $R$-module
and a complete discrete valuation ring with residue field $K$, hence isomorphic
to $K[[s_1]]$ with $s_1^e=z$ for some $e\ge 1$. The composite
$A\to B_0\hookrightarrow K[[s_1]]$ defines an integral lift
$y_1\in P(K[[s_1]])$ of $x$.

Over $F_1=K((s_1))$, writing $y_1=a(x)h_1$ exhibits a feasible vertex in
$\mathcal{B}(\GL_m,F_1)$. By Steps~1--2 applied over $F_1$, there is a unique
rational feasible norm $\alpha_1\in\mathcal{B}(\GL_m,F_1)$ closest to
$K[[s_1]]^m$. Since $x\in X(R)$ is invariant under
$\mu_e=\operatorname{Gal}(F_1/F)$, uniqueness forces $\alpha_1$ and every
lattice $\Lambda_0\supsetneq\cdots\supsetneq\Lambda_d\supseteq s_1\Lambda_0$ of
its carrier simplex to be $\mu_e$-invariant. Choose a $\mu_e$-eigenbasis
$\bar v_1,\dots,\bar v_m$ of $\Lambda_0/s_1\Lambda_0$ adapted to the flag
$\Lambda_k/s_1\Lambda_0$, with characters $\xi^{a_i}$ ($0\le a_i<e$). Lift each
$\bar v_i$ to a vector in the deepest $\Lambda_k$ containing it and project to
the $\xi^{a_i}$-eigenspace by averaging over $\mu_e$; the resulting vectors
$\tilde v_1,\dots,\tilde v_m$ form an adapted $K[[s_1]]$-basis of $\Lambda_0$
splitting $\alpha_1$ with rational exponents $q'_i$. Then
$h_i:=s_1^{-a_i}\tilde v_i$ is $\mu_e$-invariant, hence lies in $F^m$, and
$h=(h_1,\dots,h_m)$ is an $F$-basis. Setting $q_i=(q'_i+a_i)/e\in\Q$, for any
common ramification $s_2^{eM}=z$ clearing $Mq'_i\in\Z$ we have
$h\operatorname{diag}(s_2^{eMq_i})=\tilde v\operatorname{diag}(s_2^{Mq'_i})$, so
$\alpha_{h,q}$ is a feasible rational norm over $F$.
\end{proof}

\subsection{Relative constructibility and Ehrhart cancellation}\label{subsec:constructible}

Fix $H\ge 0$ and $b_1=b_H+1$, \emph{before} choosing $N$. Parametrize all
bounded $R$-lattice $d$-chains
$\tau=(\Lambda_0\supsetneq\cdots\supsetneq\Lambda_d\supseteq z\Lambda_0)$
satisfying~\eqref{eq:sandwich} by their images $\bar\Lambda_j=\Lambda_j/z^{b_1}R^m$
inside the finite-dimensional vector space $W:=z^{-b_1}R^m/z^{b_1}R^m$: the
moduli space $\cS_d$ of such chains is a finite union of locally closed
subschemes of products of Grassmannians of $z$-invariant subspaces of $W$.

Write $v_\chi(a(x)h)=P_\chi(x,h)/(f(x)^{d_\chi}(\det h)^{e_\chi})$
with $P_\chi$ regular on $X\times M_m$ and $d_\chi,e_\chi\ge0$.
Choose a base jet precision $M_4$ depending on $H$ and independent of $N$
subject to the following bounds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $M_4 \ge \max\bigl(5b_1+1,\, H+1,\, \max_{\ord_z f\le H}\ord_z(\sigma^*\eta)+1\bigr)$;
\item $M_4 \ge M_0 + (\max_{\chi\in\mathcal{W}} d_\chi)H + 1$,
where $M_0=b_1\max_\chi\sum_i|\chi_i|$. We test weight valuations
only in a basis $h\in\GL_m(R)$, so $\det h$ is a unit. The separate
test for simultaneous splitting uses~\textup{(a)}.
\end{enumerate}
Let $J_H\subset\cL_{M_4-1}(\widetilde X)$ be the constructible locus of
resolution $M_4$-jets $\bar{\tilde x}$ with $\sigma(\tilde x(0))\in B$ and
$\ord_z f(\sigma(\tilde x))\le H$, and partition $J_H=\bigsqcup_k J_{H,k}$ by
$k=\ord_z(\sigma^*\eta)$ (which is well-defined on $J_H$ by~(a)). Because
$\widetilde X$ is smooth, every point $\bar{\tilde x}\in J_H(K)$ lifts to an
actual arc $\tilde x\in\widetilde X(R)$, and for every $b\ge M_4$ the truncation
$\cL_{b-1}(\widetilde X)\to\cL_{M_4-1}(\widetilde X)$ is a smooth affine bundle
of relative dimension $(b-M_4)D$.

\begin{lemma}[Finite-jet dependence and relative constructibility]\label{lem:constructible}
Let $K\supset\C$ be any algebraically closed field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For any $\bar{\tilde x}\in J_H(K)$ and any lift $\tilde x\in\widetilde X(R)$
of $\bar{\tilde x}$, the entire feasible region $\cF(\sigma(\tilde x))$ depends
only on $\bar{\tilde x}$. In particular, the closest feasible point
$p(\bar{\tilde x})$, its carrier simplex $\sigma_p(\bar{\tilde x})\in\cS_{d_p}(K)$,
and its rational barycentric coordinates $\lambda_p(\bar{\tilde x})\in\Q_{>0}^{d_p+1}$
depend only on $\bar{\tilde x}$. The pair $(d_p,\lambda_p)$ ranges over
a finite set, although the chain $\sigma_p$ can vary in its family.
\item The graph $\Gamma_p=\bigsqcup_{d_p,\lambda_p}\Gamma_{d_p,\lambda_p}$
inside $\bigsqcup_{d_p}(J_H\times\cS_{d_p})$ is constructible, and its
projection $\Gamma_p\to J_H$ is a piecewise isomorphism.
\item For each $k$, the bounded chain family
$\cT_{H,k}:=\bigsqcup_{d=0}^m (J_{H,k}\times\cS_d)$ admits a finite
constructible partition $\cT_{H,k}=\bigsqcup_\alpha \cT_{H,k,\alpha}$,
independent of $N$, such that on each stratum $\cT_{H,k,\alpha}$: the simplex
dimension $d$ is constant; the feasible polytope $C_\tau=C_\alpha\subset\Delta^d$
in the canonical inclusion-ordered barycentric coordinates is constant; and
whether $p(\bar{\tilde x})\in\aff(\tau)$ together with the sign pattern
$(\operatorname{sgn}(p_0),\dots,\operatorname{sgn}(p_d))\in\{-,0,+\}^{d+1}$
of the barycentric coordinates of $p(\bar{\tilde x})$ in $\aff(\tau)$ is
constant.
\end{enumerate}
\end{lemma}

\begin{proof}
First we verify that simultaneous splitting of chains and truncated weight
valuations are finite-jet conditions. Let
$\tau=(\Lambda_0\supsetneq\cdots\supsetneq\Lambda_d\supseteq z\Lambda_0)\in\cS_d(K)$
and $\tau'=(\Lambda'_0\supsetneq\cdots\supsetneq\Lambda'_{d'}\supseteq z\Lambda'_0)\in\cS_{d'}(K)$
be two bounded chains (or take $\tau'=\Lambda_{\mathrm{std}}$, with
$\Lambda_0=\Lambda_{\mathrm{std}}$ if we normalize $\Lambda_{\mathrm{std}}$
first). If $h\in\GL_m(F)$ splits both with $hR^m=\Lambda_0$, then
by~\eqref{eq:sandwich} we have $h,h^{-1}\in z^{-b_1}M_m(R)$ and
$z^{2b_1}\Lambda_0\subseteq\Lambda'_r\subseteq z^{-2b_1}\Lambda_0$, so the
vertices of $\tau$ and $\tau'$ in the $h$-basis are bounded integer vectors
$w^{(j)}\in\{0,1\}^m$ and $u^{(r)}\in[-2b_1,2b_1]^m$. Put $h''=z^{b_1}h\in M_m(R)$,
and write $D_j=\operatorname{diag}(z^{w^{(j)}_i})$,
$D'_r=\operatorname{diag}(z^{u^{(r)}_i})$.

Work in the finite-dimensional quotient $W':=z^{-3b_1}R^m/z^{b_1+1}R^m$. For
every lattice $\Lambda$ satisfying~\eqref{eq:sandwich}, we have
$z^{b_1+1}R^m\subseteq z\Lambda\subseteq\Lambda\subseteq z^{-b_1}R^m\subseteq z^{-3b_1}R^m$;
moreover, since $z^{b_1}R^m\subseteq\Lambda$, the subspace
$\Lambda/z^{b_1+1}R^m\subset W'$ is recovered algebraically from its
Grassmannian coordinate $\bar\Lambda=\Lambda/z^{b_1}R^m\subset W$ as the
preimage of $\bar\Lambda$ under the canonical linear projection
$z^{-b_1}R^m/z^{b_1+1}R^m\twoheadrightarrow W$. By Nakayama's lemma over the
local ring $R$, a submodule $hD'_r R^m\subseteq z^{-3b_1}R^m$ equals
$\Lambda'_r$ if and only if its image in $W'$ (the $K$-span of
$z^s hD'_r e_i\bmod z^{b_1+1}R^m$ for $1\le i\le m$, $0\le s\le 4b_1$) equals
$\Lambda'_r/z^{b_1+1}R^m$ (and in particular $hR^m=\Lambda_0$ automatically
forces $h\in\GL_m(F)$). Because $M_4\ge 5b_1+1$, any matrix
$\tilde h''\equiv h''\pmod{z^{M_4}M_m(R)}$ satisfies
$(\tilde h-h)D'_r R^m\subseteq z^{M_4-3b_1}R^m\subseteq z^{b_1+1}R^m$, so the
equalities $hD_j R^m=\Lambda_j$ and $hD'_r R^m=\Lambda'_r$ depend only on
$\bar h''=h''\bmod z^{M_4}$, cut out a locally closed algebraic condition on
$\cS_d\times\cS_{d'}\times\cL_{M_4-1}(M_m)$ (containment in
$\Lambda_j/z^{b_1+1}R^m$ and $\Lambda'_r/z^{b_1+1}R^m$ is closed, while
attaining their full $K$-dimensions is open), and hold for every lift $h''$ of a
solution $\bar h''$. Similarly, when $h\in\GL_m(R)$ splits $\Lambda_{\mathrm{std}}$
and $\tau$ with vertex vectors $w^{(j)}\in[-b_1,b_1]^m$, condition~(b) ensures
that the truncated valuations $c_\chi=\min(\ord_z v_\chi(a(\sigma(\tilde x))h),M_0)$
depend only on $(\bar{\tilde x},\bar h)\in J_H\times\GL_m(R/z^{M_4}R)$.
Partition $B$ into finitely many locally closed pieces and fix
$\ell=\ord_z f(\sigma(\tilde x))\in\{0,\ldots,H\}$. Since $\det h$ is a unit,
prescribing $c_\chi$ amounts to requiring that $P_\chi(\sigma(\tilde x),h)$
have order exactly $c_\chi+d_\chi\ell$ if $c_\chi<M_0$ and at least
$M_0+d_\chi\ell$ if $c_\chi=M_0$. A negative exact order gives the empty set.
On each piece at fixed $\ell$ these contact loci are locally closed in the
jet space, so their finite union over the pieces and $\ell$ is constructible.

(i) For every simplex $\tau\in\cS_d(K)$ and any $h\in\GL_m(R)$ splitting
$\Lambda_{\mathrm{std}}$ and $\tau$, the polytope $C_\tau$ is determined by the
truncated valuations $c_\chi$, which for this fixed $h$ depend only on
$\bar{\tilde x}$. Since
every feasible norm lies in a simplex of $\bigcup_{d=0}^m\cS_d(K)$, the entire
set $\cF(\sigma(\tilde x))$ depends only on $\bar{\tilde x}$. Lemma~\ref{lem:closest}
then gives $p(\bar{\tilde x})$ and the finiteness of $(d_p,\lambda_p)$.

(ii) For each of the finitely many types $(d,w,c)$, Chevalley's theorem implies
that the projection $T_{\mathrm{feas}}(d,w,c)\subset J_H\times\cS_d$ of the
constructible incidence set of triples $(\bar{\tilde x},\tau,\bar h)$ is
constructible. For each type with $C_\tau\ne\emptyset$, let $D(w,c)\in\Q_{\ge 0}$
be the minimum of $Q$ on $C_\tau$ and $\lambda^*(w,c)\in\Q^{d+1}$ its unique
minimizer. For each $\delta$ in the finite set of possible values $D(w,c)$, the
locus $J^{\min}_{H,\delta}\subset J_H$ where the global minimum distance squared
equals $\delta$ is a Boolean combination of projections of
$T_{\mathrm{feas}}(d,w,c)$ to $J_H$, hence constructible. Over $J^{\min}_{H,\delta}$,
a pair $(\bar{\tilde x},\tau)$ lies in $\Gamma_{d_p,\lambda_p}$ if and only if
$(\bar{\tilde x},\tau)\in T_{\mathrm{feas}}(d_p,w,c)$ for some $(w,c)$ with
$D(w,c)=\delta$ and $\lambda^*(w,c)=\lambda_p\in\Q_{>0}^{d_p+1}$ (strict
positivity selects the unique carrier simplex). Thus each $\Gamma_{d_p,\lambda_p}$
is constructible. Because $\Gamma_p(K)\to J_H(K)$ is bijective for every
algebraically closed $K\supset\C$ (by Lemma~\ref{lem:closest} and smoothness of
$\widetilde X$), $\Gamma_p\to J_H$ is a piecewise isomorphism.

(iii) Although different splitting bases $h\in\GL_m(R)$ of
$(\Lambda_{\mathrm{std}},\tau)$ can produce different pairs $(w,c)$, they
determine the exact same polytope $C_\tau\subset\Delta^d$ in the canonical
inclusion-ordered barycentric coordinates of $\tau$. Taking finite unions of
$T_{\mathrm{feas}}(d,w,c)$ over all $(w,c)$ yielding a given polytope $C$
partitions $J_{H,k}\times\cS_d$ constructibly by $C_\tau$. Likewise, for each
$(d_p,\lambda_p)$ and each pair of bounded integer vertex tuples $(w,u)$,
whether the explicit rational vector $v_p=\sum_{r=0}^{d_p}(\lambda_p)_r u^{(r)}$
lies in $\aff(w^{(0)},\dots,w^{(d)})$ and the resulting barycentric coordinates
$(p_0,\dots,p_d)$ are static linear-algebraic properties of $(w,u,\lambda_p)$,
and are independent of the simultaneous apartment by Lemma~\ref{lem:building}(ii)
(since for any $y\in\tau^\circ$ the intrinsic segment $(1-\varepsilon)y+\varepsilon p$
determines whether $p\in\aff(\tau)$ and recovers $p_i$). Projecting the
constructible incidence sets of $(\bar{\tilde x},\tau,\sigma_p,\bar h'')$ with
$(\bar{\tilde x},\sigma_p)\in\Gamma_{d_p,\lambda_p}$ onto $J_{H,k}\times\cS_d$
and taking Boolean combinations yields the desired finite constructible
partition $\{\cT_{H,k,\alpha}\}$, independent of $N$.
\end{proof}

Now define the positive integer $M$ once and for all (uniformly in $H$): let
$\mathcal{N}:=\mathcal{W}\cup\{e_r:1\le r\le m\}\cup\{e_r-e_s:1\le r<s\le m\}\subset\Z^m$
be the finite set of weight and wall normals on the chart, and let $M$ be the
least common multiple of all nonzero $m\times m$ determinants $|\det A|$ formed
from rows of $\mathcal{N}$. For the coefficient rings put
\[
 \mathcal A=K_0(\mathrm{Var}_\C)[\LL^{-1}],\qquad
 \mathcal R=\mathcal A\bigl[([\GL_k])_{k\ge 1}^{-1}\bigr],\qquad
 \mathcal A_\Q=\mathcal A\otimes_\Z\Q,\quad
 \mathcal R_\Q=\mathcal R\otimes_\Z\Q.
\]

\begin{lemma}[Face reassignment, uniform Ehrhart period, and relative constant term]\label{lem:ehrhart}
Form the cutoff sum $S_H(N)\in\mathcal R$ by dividing~\eqref{eq:cov} by
$[Q_\rho]\LL^{-m^2}$ and summing over all $\rho$ for the given $N$.
For $q\in\Z_{\ge 1}$ the image of $S_H(Mq)$ in $\mathcal R_\Q$ is given by
a polynomial $P_H(q)$ of degree at most $m$ with coefficients in
$\operatorname{im}(\mathcal A_\Q\to\mathcal R_\Q)$. Its constant term is
the truncated resolution integral
\begin{equation}\label{eq:trunc-res}
 P_H(0) = \sum_{k} [J_{H,k}]\,\LL^{-M_4 D - k}
 \quad\text{in }\mathcal R_\Q.
\end{equation}
In the binomial basis one has, already in $\mathcal R$,
$S_H(Mq)=\sum_{i=0}^m B_i\binom qi$ with
$B_i\in\operatorname{im}(\mathcal A\to\mathcal R)$ and $B_0$ given by the
same sum on the right.
\end{lemma}

\begin{proof}
\emph{Step 1: Coset integration.} Fix $N=Mq$ and choose $b\ge\max(M_4,2b_H+1)$
sufficiently large for Lemma~\ref{lem:cov}. For a fixed
$\rho=(a_1,\dots,a_m)$ ($0\le a_1\le\cdots\le a_m<N$), put $q_i=a_i/N\in[0,1)$.
By Lemma~\ref{lem:building}(iii), the distinct values
$0\le\gamma_0<\cdots<\gamma_c<1$ determine the simplex dimension $d\in\{c,c+1\}$
and strictly positive barycentric coordinates $\lambda(\rho)\in\frac{1}{N}\Z_{>0}^{d+1}$
with $\sum\lambda_j=1$, while the matrix $h=z^{-b_H}h'$ determines the carrier
chain $\sigma_y=(\Lambda_0\supsetneq\cdots\supsetneq\Lambda_d\supseteq z\Lambda_0)\in\cS_d$
of $\alpha_{h,q}$ (with $\Lambda_0=hR^m$ and the flag $\Lambda_j/z\Lambda_0$
matching the block multiplicities of $\rho$). Two matrices $h,\tilde h$ give
the same chain $\sigma_y$ if and only if $h^{-1}\tilde h\in H_\rho$
(testing preservation of $\Lambda_0$ and the flag $\Lambda_j/z\Lambda_0$, which
matches the upper block parabolic $Q_\rho$ of Lemma~\ref{lem:twisted-model}(iv)),
and replacing $h$ by $hu$ ($u\in H_\rho$) multiplies $y=a(x)hD_\rho$ on the
right by $D_\rho^{-1}uD_\rho\in G(K[[s]])$, preserving $\mathcal{A}_{H,N,\rho}$.

On each fixed-dimension stratum of $\cS_d$, the quotients
$\Lambda_j/z\Lambda_0\subset\Lambda_0/z\Lambda_0$ form an algebraic flag of
vector bundles, and $\Lambda_j/z^{b_1+1}R^m\to\Lambda_j/z\Lambda_0$ is a
surjection of vector bundles. Zariski-locally on $\cS_d$, lifting an adapted
frame of $\Lambda_0/z\Lambda_0$ to sections in $\Lambda_j$ (with zero higher
$z$-coefficients) gives an algebraic section $h(\sigma_y)$ of $R$-bases of
$\Lambda_0$ adapted to $\sigma_y$, with constant
$\Delta=\ord_z\det h(\sigma_y)=\dim_K(z^{-b_1}R^m/\Lambda_0)-b_1 m$.
For a feasible carrier the inverse bound $z^{b_H}h^{-1}\in M_m(R)$ gives
$z^{b_H}R^m\subseteq hR^m=\Lambda_0$, independently of the adapted basis. Since
$b_2=b-b_H\ge b_H+1$, we have $z^{b_2}M_m(R)\subset h(\sigma_y)zM_m(R)$, so
writing $u=u_0+zu_1$ ($u_0\in Q_\rho$, $u_1\in M_m(R)$) shows that
$h(\sigma_y)H_\rho\bmod z^{b_2}M_m(R)$ is a piecewise trivial
$Q_\rho\times\A^{b_2m^2-m\Delta-m^2}$-bundle (the $K$-dimension of
$h(\sigma_y)zM_m(R)/z^{b_2}M_m(R)$ is $b_2m^2-m\Delta-m^2$, since left
multiplication by $h(\sigma_y)$ on $M_m(F)$ has determinant
$(\det h(\sigma_y))^m$). Multiplying by the Haar weight $\LL^{m\Delta-b_2m^2}$
in~\eqref{eq:cov} and dividing by the gauge volume $[Q_\rho]\LL^{-m^2}$ cancels
the matrix fibre completely. Moreover, by Lemma~\ref{lem:constructible}(i),
feasibility depends only on the projection of $\bar{\tilde x}$ to $J_{H,k}$, so
the smooth affine bundle $J_{H,k}^{(b)}\to J_{H,k}$ cancels $\LL^{(b-M_4)D}$
against $\LL^{-bD}$.

Conversely, a feasible chain $\sigma$ with positive barycentric
coordinates $\mu_0,\ldots,\mu_d$ in $\frac1N\Z$ determines a unique
sorted $\rho$. In an adapted basis, assign the exponent
$\sum_{\ell=j}^d\mu_\ell$ to each of the
$\dim_K(\Lambda_{j-1}/\Lambda_j)$ directions lost at step $j$,
$1\le j\le d$. Assign zero to the remaining
$\dim_K(\Lambda_d/z\Lambda_0)$ directions. These exponents lie in
$[0,1)$ since $\mu_0>0$. Multiplying by $N$ and sorting gives the
$a_i$, and all ordered adapted bases give the same $H_\rho$-coset.
This also covers $d=0$ and the case $\Lambda_d=z\Lambda_0$.
Thus each grid point occurs once in the following identity in
$\mathcal R$ before rationalization.
\begin{equation}\label{eq:grid-sum}
 S_H(N) = \sum_{k} \LL^{-M_4 D - k}\,
 \bigl[\cG_{H,N}|_{J_{H,k}}\bigr],
\end{equation}
where
\[
 \cG_{H,N}|_{J_{H,k}}
 := \bigsqcup_{d=0}^m
    \bigsqcup_{\substack{\mu\in\frac{1}{N}\Z_{>0}^{d+1}\\ \sum\mu_i=1}}
    \bigl\{(\bar{\tilde x},\sigma)\in J_{H,k}\times\cS_d :
    (\sigma,\mu)\text{ is feasible for }\bar{\tilde x}\bigr\}.
\]

\emph{Step 2: Face reassignment and bijection.} For any feasible point
$y\in\cF(\bar{\tilde x})$, define its \emph{assigned simplex} $\tau(y)$ to be
the carrier simplex of $(1-\varepsilon)y+\varepsilon p(\bar{\tilde x})$ for
sufficiently small $\varepsilon>0$. By local finiteness of the walls in a
simultaneous apartment containing $y$ and $p$, $\tau(y)$ is well-defined and
intrinsic (by Lemma~\ref{lem:building}(ii)). By convexity of $\cF(\bar{\tilde x})$,
the point $(1-\varepsilon)y+\varepsilon p$ is feasible and lies in
$\tau(y)^\circ$, so $\tau(y)$ already lies in $\bigcup_{d=0}^m\cS_d$
(satisfying~\eqref{eq:sandwich}). For a given $\tau\in\cS_d$, choose a
simultaneous apartment containing $\tau$ and $p$: if $p\notin\aff(\tau)$, then
no $y$ has $\tau(y)=\tau$ and we set $A_\tau=\emptyset$. If
$p\in\aff(\tau)$ with barycentric coordinates
$(p_0,\dots,p_d)$, then a point $y=\sum\lambda_i v_i\in C_\tau$ has
$(1-\varepsilon)\lambda_i+\varepsilon p_i>0$ for all $i$ and small
$\varepsilon>0$ if and only if $\lambda_i>0$ whenever $p_i\le 0$. Hence the set
of feasible points assigned to $\tau$ is precisely
\[
 A_\tau := C_\tau \setminus \bigcup_{i\in S} F_i,\qquad
 S:=\{i:p_i\le 0\},\qquad F_i:=\{y\in C_\tau:\lambda_i(y)=0\},
\]
and the sets $A_\tau$ ($\tau\in\bigcup_{d=0}^m\cS_d$) partition
$\cF(\bar{\tilde x})$.

On each stratum $\cT_{H,k,\alpha}$ of Lemma~\ref{lem:constructible}(iii) with
$p\in\aff(\tau)$, the subset $A_\alpha\subset\Delta^d$ is constant; let
$L_\alpha(N):=A_\alpha\cap\frac{1}{N}\Z^{d+1}$ be its finite list of
$1/N$-grid points (unimodularity in Lemma~\ref{lem:building}(iv) identifies
grid points with $N\lambda_i\in\Z$). Define
\[
 \Phi_{H,k,N}\colon
 \bigsqcup_{\alpha} \bigl(\cT_{H,k,\alpha}\times L_\alpha(N)\bigr)
 \longrightarrow \cG_{H,N}|_{J_{H,k}}
\]
by sending $((\bar{\tilde x},\tau),\lambda)$ to
$(\bar{\tilde x},\sigma,\lambda|_{\supp(\lambda)})$, where $\sigma$ retains
only the lattices $\Lambda_i$ of $\tau$ with $\lambda_i>0$ (which still satisfy
$\Lambda_{i_0}\supsetneq\cdots\supsetneq\Lambda_{i_r}\supseteq z\Lambda_0\supseteq z\Lambda_{i_0}$).
For each fixed $\lambda\in L_\alpha(N)$, deleting the zero indices is a
coordinate projection between products of Grassmannians, hence an algebraic
morphism. Because $\tau(y)$ is unique and extending the barycentric coordinates
on $\sigma$ by zeros on $\tau\setminus\sigma$ recovers $\lambda$,
$\Phi_{H,k,N}$ is bijective on $K$-points for every algebraically closed
$K\supset\C$, hence a piecewise isomorphism. Therefore
\begin{equation}\label{eq:strata-count}
 \bigl[\cG_{H,N}|_{J_{H,k}}\bigr]
 = \sum_{\alpha} \#L_\alpha(N)\,\bigl[\cT_{H,k,\alpha}\bigr].
\end{equation}

\emph{Step 3: Uniform Ehrhart period and constant term.}
For any stratum $\alpha$ with $p\in\aff(\tau)$ and any subset $J\subseteq S$,
the face intersection $F_J:=\bigcap_{i\in J}F_i$ (with $F_\emptyset=C_\tau$) is
cut out in apartment coordinates by integer inequalities whose normal vectors
lie in $\mathcal{N}$ up to sign. By Cramer's rule and the definition of $M$, every vertex
of $F_J$ lies in $\frac{1}{M}\Z^m$, hence (by unimodularity) in
$\frac{1}{M}\Z^{d+1}$ in barycentric coordinates, independently of $H$ and $p$.
Eliminate $\lambda_0=1-\sum_{i=1}^d\lambda_i$ before dilating. For $N=Mq$
the grid count on $F_J$ is the number of lattice points in $q(MF_J)$ in
these $d$ coordinates. It is zero for an empty face. Otherwise $MF_J$ is a
lattice polytope, so Ehrhart's theorem~\cite{Ehrhart} gives an integer-valued
polynomial in $\Q[q]$ of degree $\dim F_J\le d\le m$ with constant term $1$.
Its monomial coefficients need not be integral, as seen from
$\binom{q+2}{2}$ for the standard triangle.
By inclusion-exclusion, $f_\alpha(q):=\#L_\alpha(Mq)$ for $q\ge 1$ likewise
extends to an integer-valued polynomial in $\Q[q]$ of degree at most $m$ with
\[
 \CT_q\,\#L_\alpha(Mq) = \sum_{J\subseteq S}(-1)^{|J|}\mathbf{1}_{F_J\ne\emptyset}.
\]
We evaluate this constant term whenever $C_\alpha\ne\emptyset$ (otherwise
$\#L_\alpha(Mq)\equiv 0$):
\begin{itemize}[leftmargin=2em]
\item If $p_i>0$ for all $i$ (so $\tau=\sigma_p$), then $S=\emptyset$ and
$\CT_q\,\#L_\alpha(Mq)=1$.
\item If $p_i\ge 0$ for all $i$ and $S=\{i:p_i=0\}\ne\emptyset$, then
$p\in\bigcap_{i\in S}F_i$, so every $F_J$ is nonempty and
$\sum_{J\subseteq S}(-1)^{|J|}=(1-1)^{|S|}=0$.
\item If $S_-:=\{i:p_i<0\}\ne\emptyset$, define on $C_\alpha$ the continuous
function
\[
 t(y) := \min_{i\in S_-}\frac{\lambda_i(y)}{\lambda_i(y)-p_i}\in[0,1)
\]
and the homotopy $\mathcal{H}(y,s):=(1-st(y))y+st(y)p$ for $s\in[0,1]$. For $j\in S_-$,
$\lambda_j(\mathcal{H}(y,s))=\lambda_j(y)-st(y)(\lambda_j(y)-p_j)\ge 0$ with equality at
$s=1$ for a minimizing index $j$; for $j\notin S_-$, $p_j\ge 0$ keeps
$\lambda_j(\mathcal{H}(y,s))\ge 0$. By convexity of $\cF$, $\mathcal{H}(y,s)\in C_\alpha$ for all
$s\in[0,1]$, and $\mathcal{H}(y,1)\in\bigcup_{j\in S_-}F_j\subseteq U_\alpha:=\bigcup_{i\in S}F_i$.
Moreover, $\mathcal{H}$ preserves $U_\alpha$: if $\lambda_i(y)=0$ for some $i\in S_-$,
then $t(y)=0$ so $\mathcal{H}(y,s)=y$; if $\lambda_i(y)=0$ with $p_i=0$, then
$\lambda_i(\mathcal{H}(y,s))=0$ for all $s$. Hence $U_\alpha$ is homotopy equivalent to
the nonempty convex polytope $C_\alpha$, so its topological Euler
characteristic is $\chi(U_\alpha)=\chi(C_\alpha)=1$. Since $\{F_i\}_{i\in S}$
is a closed cover of $U_\alpha$ by compact convex polytopes, inclusion-exclusion
of Euler characteristics yields
$\CT_q\,\#L_\alpha(Mq)=1-\chi(U_\alpha)=0$.
\end{itemize}
Substitution in~\eqref{eq:strata-count} and~\eqref{eq:grid-sum} now gives
$P_H\in\operatorname{im}(\mathcal A_\Q\to\mathcal R_\Q)[q]$ of degree at
most $m$. For the integral assertion use Newton's formula
$f_\alpha(q)=\sum_{i=0}^m(\Delta_q^i f_\alpha)(0)\binom qi$, where
$\Delta_q f(q)=f(q+1)-f(q)$. These differences are integers since the
values at all nonnegative integers, including the computed value at zero,
are integers. Thus the same substitution gives the stated $B_i$ in
$\mathcal R$. Only strata with all $p_i>0$ contribute to $B_0$. For each
$k$ their disjoint union is the graph $\Gamma_p|_{J_{H,k}}$, of class
$[J_{H,k}]$ by Lemma~\ref{lem:constructible}(ii). This gives the integral
constant and hence~\eqref{eq:trunc-res} after rationalization.
\end{proof}

\subsection{Removing the cutoff and proving Theorem~\ref{prop:glvol}}\label{subsec:convergence}

The degree bound and period are uniform in $H$. Consequently it
suffices to control the tail at each fixed $N$, since the constant
term is determined by $m+1$ fixed interpolation nodes.

\begin{lemma}[Tail vanishing on twisted models]\label{lem:tail}
Fix $N\ge 1$ and $\rho$. For each connected component $V$ of $P^\rho$, the
normalized motivic volume of the cutoff tail
$\{y\in W_\rho(R):y(0)\in V_B,\ \ord_z f_\rho(y)>H\}$, after applying
$\iota\circ E_c$, converges to $0$ in
$\Q(u,v)((w_0))$ as $H\to\infty$.
\end{lemma}

\begin{proof}
Since $W_\rho$ is smooth (hence flat, so every irreducible component dominates
$\A^1_z$) over $\A^1_z$ and its generic fibre
$W_\rho|_{\Gm}\simeq P\times\Gm$ is irreducible, $W_\rho$ is irreducible and
$f_\rho\in\cO(W_\rho)$ is nonzero. Cover $W_\rho$ by finitely many affine opens
$V_\alpha$ admitting \'etale $\A^1_z$-morphisms
$\psi_\alpha\colon V_\alpha\to\A^n_{\A^1_z}$ with coordinates
$y=(y_1,\dots,y_n)$. Since $\psi_\alpha$ is dominant and finite-to-one,
$f_\rho|_{V_\alpha}$ satisfies a minimal polynomial relation
$A_r(z,y)f_\rho^r+\cdots+A_1(z,y)f_\rho+P_0(z,y)=0$ with
$A_i,P_0\in\C[z,y_1,\dots,y_n]$ and $P_0\ne 0$. Any arc $y\in V_\alpha(R)$ with
$\ord_z f_\rho(y)>H$ satisfies $\ord_z P_0(z,y(z))>H$.

Let $b_0=\deg_y P_0(z,y)\ge 0$ be the total degree of $P_0$ in
$(y_1,\dots,y_n)$. If $b_0=0$, then $P_0(z)\in\C[z]\setminus\{0\}$ has a fixed
valuation $c$, so the tail is empty for $H\ge c$. If $b_0>0$, pick a vector
$v\in\C^n$ at which the homogeneous degree-$b_0$ part $P_{0,b_0}(z,v)\in\C[z]$
is nonzero, and perform a $\C$-linear coordinate change setting $v=e_1$. Then
the leading $y_1^{b_0}$-coefficient of $P_0(z,y)$ is a nonzero polynomial
$g(z)\in\C[z]$ of fixed valuation $c=\ord_z g(z)\ge 0$, independent of
$y'=(y_2,\dots,y_n)$.

Fix $H>c$, put $k=\lfloor(H-c)/b_0\rfloor$ and $b=H+1$, and consider the closed
locus $Z_{H,b}=\{\bar y\in\cL_{b-1}(\A^n):\ord_z P_0(z,\bar y)>H\}$. Fix any
jet $\bar y'\in\cL_{b-1}(\A^{n-1})$ and lift it to an arc $y'\in R^{n-1}$.
Over $\overline{K((z))}$, write
$P_0(z,y_1,y'(z))=g(z)\prod_{i=1}^{b_0}(y_1-\alpha_i)$. Any lift $y_1\in R$ of
a fibre point $\bar y_1\in\cL_{b-1}(\A^1)$ in $Z_{H,b}$ satisfies
$c+\sum_{i=1}^{b_0}\ord_z(y_1-\alpha_i)>H$, so $\ord_z(y_1-\alpha_i)>k$ for
some $i$. By the ultrametric inequality, two such arcs $y_1,\tilde y_1\in R$
matching the same root $\alpha_i$ satisfy $\ord_z(y_1-\tilde y_1)>k$, hence
$y_1\equiv\tilde y_1\pmod{z^{k+1}}$ (even if $\alpha_i\notin F$). Thus at most
$b_0$ values of $\bar y_1\bmod z^{k+1}$ occur over $\bar y'$, leaving at most
$b-(k+1)$ free coefficients in $\bar y_1$. Hence
$\dim Z_{H,b}\le b(n-1)+b-(k+1)=bn-(k+1)$. Because
$\cL_{b-1}(V_\alpha)\to\cL_{b-1}(\A^n)$ is \'etale (hence quasi-finite), the
preimage in $\cL_{b-1}(V_\alpha)$ also has dimension at most $bn-(k+1)$. Thus
the normalized dimension of the tail is at most $-(k+1)\to-\infty$ as
$H\to\infty$. Since $j_\rho(V)$ is independent of $H$, applying $\iota\circ E_c$
sends the tail volume to $0$ in $\Q(u,v)((w_0))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:glvol}]
Work on a single affine chart with frame size $m$ and uniform period $M$ as
above. Extend $E_c$ to $\mathcal R_\Q\to\Q(u,v)$ by $\Q$-linearity and
apply it coefficientwise to $P_H$ in Lemma~\ref{lem:ehrhart}. The resulting
polynomial $F_H(q)\in\Q(u,v)[q]$ has degree at most $m$, equals
$E_c(S_H(Mq))$ for $q\ge 1$, and has constant term $I_H$ given by the
realization of~\eqref{eq:trunc-res}. Write $S(q)=S_B(Mq)$ for the full
Hodge sum. By Lagrange
interpolation at the $m+1$ fixed points $q=1,\dots,m+1$, we have for every
$q\in\Z_{\ge 1}$:
\begin{align}
 F_H(q) &= \sum_{j=1}^{m+1} L_j(q)\,F_H(j),
 \qquad L_j(q):=\prod_{\substack{1\le r\le m+1\\r\ne j}}\frac{q-r}{j-r},
 \label{eq:lagrange-q}\\
 I_H = F_H(0) &= \sum_{j=1}^{m+1} (-1)^{j-1}\binom{m+1}{j} F_H(j).
 \label{eq:lagrange-0}
\end{align}
For each fixed $q\in\Z_{\ge 1}$, there are finitely many $\rho$ at $N=Mq$ with
fixed group factors $E_c(C_\rho)$, so Lemma~\ref{lem:tail} gives
$\lim_{H\to\infty}\iota(F_H(q))=\iota(S(q))$ in $\Q(u,v)((w_0))$. Since the
sums in~\eqref{eq:lagrange-q}--\eqref{eq:lagrange-0} are finite with constant
$\Q$-coefficients independent of $H$, letting $H\to\infty$
in~\eqref{eq:lagrange-q} gives
$\iota(S(q))=\sum_{j=1}^{m+1} L_j(q)\,\iota(S(j))$ for every $q\in\Z_{\ge 1}$.
By injectivity of $\iota$, we obtain $S(q)=\sum_{j=1}^{m+1} L_j(q)S(j)$ in
$\Q(u,v)$, proving that $S(q)$ is a polynomial in $q$ (hence in $N=Mq$) of
degree at most $m$, with constant term
$\CT_q S(q)=\sum_{j=1}^{m+1}(-1)^{j-1}\binom{m+1}{j}S(j)$.

Finally, we compute $\lim_{H\to\infty}\iota(I_H)$ on the log resolution
$\sigma\colon\widetilde X\to X$ with $\sigma^{-1}(V(f))=\sum_{r=1}^s m_r E_r$
and $\operatorname{div}(\sigma^*\eta)=\sum_{r=1}^s a_r E_r$ ($a_r\ge 0$,
$m_r\ge 1$). For each $J\subseteq\{1,\dots,s\}$, put
$E_{J,B}^\circ=\bigl(\bigcap_{r\in J}E_r\setminus\bigcup_{r\notin J}E_r\bigr)\cap\sigma^{-1}(B)$.
In local \'etale coordinates along $E_J^\circ$ adapted to the simple normal
crossings divisor, the locus of jets with centre in $E_{J,B}^\circ$ and contact
orders $k_r=\ord_z(E_r(\tilde x))\ge 1$ ($r\in J$) has normalized measure
$[E_{J,B}^\circ]\LL^{-D}\prod_{r\in J}\bigl((\LL-1)\LL^{-k_r}\bigr)$.
Weighting by $\LL^{-\ord_z(\sigma^*\eta)}=\prod_{r\in J}\LL^{-a_r k_r}$ and
summing over all tuples $(k_r)_{r\in J}$ with $\sum_{r\in J} m_r k_r\le H$ gives
\[
 I_H = \sum_{J\subseteq\{1,\dots,s\}} E_c(E_{J,B}^\circ)\,t^{-D}
 \sum_{\substack{k_r\ge 1\,(r\in J)\\ \sum m_r k_r\le H}}
 \prod_{r\in J}\bigl((t-1)t^{-k_r(a_r+1)}\bigr).
\]
For $J=\emptyset$ there is no omitted tail, which also covers $s=0$.
For $J\ne\emptyset$, since $a_r+1\ge 1$ and $\iota(t^{-1})=w_0^2 t^{-1}$,
the omitted inner sum over $\sum m_r k_r>H$ has $w_0$-valuation at least
$2H/(\max_{r\in J}m_r)-2|J|\to\infty$ as
$H\to\infty$. Thus $\iota(I_H)$ converges in $\Q(u,v)((w_0))$ to the image
under $\iota$ of
\begin{align*}
 \sum_{J\subseteq\{1,\dots,s\}} E_c(E_{J,B}^\circ)\,t^{-D}
 \prod_{r\in J}\left((t-1)\sum_{k=1}^\infty t^{-k(a_r+1)}\right)
 &= t^{-D}\sum_{J\subseteq\{1,\dots,s\}} E_c(E_{J,B}^\circ)
   \prod_{r\in J}\frac{t-1}{t^{a_r+1}-1} \\
 &= t^{-D}\Est(X;B),
\end{align*}
where auxiliary components with $a_r=0$ contribute $(t-1)/(t-1)=1$. Passing to
the limit in~\eqref{eq:lagrange-0} and using injectivity of $\iota$ yields
$\CT_q S(q)=t^{-D}\Est(X;B)$, completing the proof.
\end{proof}

\section{Vector-bundle moduli, cyclic traces, and exact denominators}\label{sec:Atype}

We now prove Theorem~\ref{thm:Ares}. Keep the notation of
Section~\ref{sec:intro}: $C$ is a smooth connected complex projective curve of
genus $g\ge 2$, $d=g-1$, $J=\Pic^0(C)$, $t=uv$, $r\ge 2$, $e\in\Z$,
$\lambda=e/r$, and $L\in\Pic^e(C)$. Write $X$ for either coarse moduli space
$U(r,e)$ ($\delta=0$) or $\SU(r,L)$ ($\delta=1$), of dimension
\[
 D = dr^2 + 1 - \delta g.
\]
Let $\fB(r,e)$ be the smooth stack of semistable rank-$r$ degree-$e$ bundles
on $C$. We call $k>0$ an allowed rank if $k\lambda\in\Z$ and then
write $\fB_k=\fB(k,k\lambda)$ and $U_k=U(k,k\lambda)$.
Let $\fB(r,e)^{\mathrm{rig}}$ be the rigidification of $\fB(r,e)$ by the central
$\Gm$ of scalar bundle automorphisms. Set $\cX:=\fB(r,e)^{\mathrm{rig}}$ when
$\delta=0$, and let $\cX$ be the fibre of the determinant morphism
$\det\colon\fB(r,e)^{\mathrm{rig}}\to\Pic^e(C)$ over the point $L$ of the
Picard \emph{variety} when $\delta=1$.

\subsection{Frame quotient geometry and canonical isomorphism}\label{subsec:frame-geom}

First handle the exceptional case $r=g=2$ with $e$ even. Choose
$T\in\Pic^{-e/2}(C)$ with $T^{\otimes 2}\simeq L^{-1}$, possible by
surjectivity of $[2]$ on $J$. Tensoring by $T$ identifies $\SU(2,L)$ with
$\SU(2,\cO_C)$, which is isomorphic to $\PP^3$ by
Narasimhan--Ramanan~\cite{NR}, so $\SU(2,L)$ is smooth. Moreover, pulling back
$U(2,e)\to\Pic^e(C)$ along the finite \'etale map $J\to\Pic^e(C)$,
$A\mapsto L\otimes A^{\otimes 2}$, identifies the pullback with
$\SU(2,L)\times J$ via $(E,A)\mapsto(E\otimes A^{-1},A)$, with deck group
$J[2]$ acting freely on the $J$-factor; hence $U(2,e)$ is also smooth. In this
case $r_0=r/2=1$, $h=\gcd(1,e)=1$, and $\Est=\IE$ holds directly for both
spaces. We exclude $(r,g,e)=(2,2,\text{even})$ for the remainder of the proof.

\begin{lemma}[Smooth $\GL$-quotient charts and canonical isomorphism]\label{lem:frame-geom}
Assume $(r,g,e)\ne(2,2,\text{even})$. For both $\delta=0$ and $\delta=1$, the
good moduli morphism $\pi\colon\cX\to X$ satisfies all hypotheses of
Theorem~\ref{prop:glvol}.
\end{lemma}

\begin{proof}
\emph{Step 1: Smoothness and affine $\GL_{m^2}$-presentations.}
Because $\dim C=1$, $\Ext^2(E,E)=0$ for every bundle $E$, so $\fB(r,e)$ is
smooth of dimension $dr^2$ and $\fB(r,e)^{\mathrm{rig}}$ is smooth of dimension
$dr^2+1$. In characteristic zero, $\frac{1}{r}\mathrm{id}_E$ splits the trace
map $\Tr\colon R\Gamma(C,\End(E))[1]\to R\Gamma(C,\cO_C)[1]$, so
$\det\colon\fB(r,e)^{\mathrm{rig}}\to\Pic^e(C)$ is smooth of relative dimension
$dr^2+1-g$, and its fibre $\cX$ over $L$ is smooth of dimension $D$.

The standard bounded Quot construction for $n\gg 0$ presents $\fB(r,e)$ as
$[R^{\mathrm{ss}}/\GL_m]$ and $\fB(r,e)^{\mathrm{rig}}$ as
$[R^{\mathrm{ss}}/\PGL_m]$, where $R^{\mathrm{ss}}$ is a smooth quasi-projective
scheme and $R^{\mathrm{ss}}\to U(r,e)$ is a good GIT quotient by $\PGL_m$.
Hence $U(r,e)$ is covered by finitely many affine opens $U_\nu$ whose preimages
$P_\nu\subset R^{\mathrm{ss}}$ are smooth affine $\PGL_m$-invariant schemes
with affine good quotients $P_\nu\to U_\nu$.

For $\delta=1$, write $\cX_L=\fB(r,e)^{\mathrm{rig}}\times_{\Pic^e(C)}\{L\}$,
$U_{\nu,L}=U_\nu\times_{\Pic^e(C)}\{L\}$, and
$P_{\nu,L}=P_\nu\times_{\Pic^e(C)}\{L\}$. Because $R^{\mathrm{ss}}\to\fB(r,e)^{\mathrm{rig}}$
is a smooth $\PGL_m$-torsor and $\det\colon\fB(r,e)^{\mathrm{rig}}\to\Pic^e(C)$
is smooth, the composite $\det\colon R^{\mathrm{ss}}\to\Pic^e(C)$ is smooth.
Hence $P_{\nu,L}$ is smooth (in particular reduced) and closed in the affine
scheme $P_\nu$ (hence affine). Letting
$\mathcal{I}\subset\cO(U_\nu)=\cO(P_\nu)^{\PGL_m}$ be the ideal of $U_{\nu,L}$,
exactness of $\PGL_m$-invariants in characteristic zero applied to
$\cO(P_\nu)^{\oplus s}\twoheadrightarrow\mathcal{I}\cO(P_\nu)$ (using
generators of $\mathcal{I}$) gives $(\mathcal{I}\cO(P_\nu))^{\PGL_m}=\mathcal{I}$,
and hence $\cO(U_{\nu,L})=\cO(U_\nu)/\mathcal{I}=\cO(P_{\nu,L})^{\PGL_m}$.
Thus $P_{\nu,L}\to U_{\nu,L}$ is an affine good $\PGL_m$-quotient, so the
scheme-theoretic fibre $U(r,e)_L:=U(r,e)\times_{\Pic^e(C)}\{L\}$ is the good
moduli space of $\cX_L$, and $\cO(U_{\nu,L})\subset\cO(P_{\nu,L})$ is reduced
(so $U(r,e)_L=\SU(r,L)$ and $U_{\nu,L}=U_\nu\cap\SU(r,L)$ as schemes).
Moreover, consider the finite \'etale morphism
\begin{equation}\label{eq:etale-det}
 J\longrightarrow\Pic^e(C),\qquad A\longmapsto L\otimes A^{\otimes r}.
\end{equation}
Tensoring by a Poincar\'e line bundle on $C\times J$ induces a stack
isomorphism
$\cX_L\times J\xrightarrow{\sim}\fB(r,e)^{\mathrm{rig}}\times_{\Pic^e(C)} J$
over $J$, with deck action $(E,A)\mapsto(E\otimes\xi^{-1},A\otimes\xi)$ for
$\xi\in J[r]$. Since taking good moduli spaces commutes with flat (hence finite
\'etale) base change (directly visible on affine charts via flat base change of
$\PGL_m$-invariants), this descends to a scheme isomorphism
$\SU(r,L)\times J\xrightarrow{\sim} U(r,e)\times_{\Pic^e(C)} J$ over $J$ with
the same $J[r]$-deck action. In particular, $U(r,e)\to\Pic^e(C)$ is
\'etale-locally trivial with fibre $\SU(r,L)$.

To replace $\PGL_m$ by a general linear group on any affine chart $P\to U$ (in
either setting $\delta\in\{0,1\}$), embed $\PGL_m\hookrightarrow\GL(\mathfrak{gl}_m)=\GL_{m^2}$
as a closed subgroup via the adjoint representation, and form the affine GIT
quotient $\widetilde P:=(P\times\GL_{m^2})/\PGL_m$ for the action
$(p,g)\cdot h=(ph,h^{-1}g)$ (commuting with right multiplication on $\GL_{m^2}$).
The base of this construction is $\PGL_m\backslash\GL_{m^2}$, identified
with $\GL_{m^2}/\PGL_m$ by inversion. It is smooth affine by reductivity,
and the projection from $\GL_{m^2}$ is an \'etale-locally trivial $\PGL_m$-torsor.
Every $\PGL_m$-orbit in $P\times\GL_{m^2}$ is closed (being the graph
over a closed coset in $\GL_{m^2}$) with trivial stabilizer. By faithfully flat
descent, $\widetilde P\to\PGL_m\backslash\GL_{m^2}$ is an \'etale-locally trivial $P$-bundle,
so $\widetilde P$ is smooth and affine, $[P/\PGL_m]\simeq[\widetilde P/\GL_{m^2}]$,
and $\cO(\widetilde P)^{\GL_{m^2}}=\cO(P)^{\PGL_m}=\cO(U)$.

\emph{Step 2: Singularities, codimension, and $\pi^*\omega_X\simeq\omega_{\cX}$.}
Both $U(r,e)$ and $\SU(r,L)$ are irreducible and normal (as recalled
in~\cite{DN}), and are locally factorial by Dr\'ezet--Narasimhan~\cite[Theorem~A]{DN}.
By Boutot~\cite{Boutot} applied to
the smooth affine quotient charts, both have rational singularities, hence are
Cohen--Macaulay with Cartier canonical divisor, i.e.\ Gorenstein canonical
(rationality gives $\sigma_*\omega_{\widetilde X}=\omega_X$ on any resolution,
so all discrepancies are nonnegative).

Stable bundles of rank $r$ and degree $e$ exist for $g\ge 2$ by
\cite[Remark~5.1]{MR}, and tensoring by $J$ reaches every determinant $L$; over
the stable open locus $X^{\mathrm{s}}$, $\pi^{-1}(X^{\mathrm{s}})=\cX^{\mathrm{s}}$
and $\pi|_{\cX^{\mathrm{s}}}\colon\cX^{\mathrm{s}}\xrightarrow{\sim}X^{\mathrm{s}}$
is an isomorphism. Every strictly semistable bundle fits into an extension
$0\to E_1\to E\to E_2\to 0$ with $E_1\in\fB_p$, $E_2\in\fB_q$ for integers
$p,q\ge 1$, $p+q=r$, $p\lambda,q\lambda\in\Z$. On the coarse space, the image
of direct sums $E_1\oplus E_2$ has codimension at least
$(dr^2+1)-(d(p^2+q^2)+2)=2dpq-1$ in both settings (by~\eqref{eq:etale-det}).
On the stack, locally on a smooth atlas $S$ for $\fB_p\times\fB_q$,
the complex $R\mathrm{pr}_*\mathcal{H}om(E_2,E_1)$ for
$\mathrm{pr}\colon C\times S\to S$ is represented by a two-term complex of
vector bundles $[V^0\to V^1]$ in degrees $0,1$. By Riemann--Roch at equal
slope, its virtual rank is $\rk V^0-\rk V^1=\chi(E_2^\vee\otimes E_1)=-dpq$.
The shift by $[1]$ places $V^0,V^1$ in degrees $-1,0$ and presents
the pullback of the extension stack $\mathfrak{E}_{p,q}$ to $S$
as $[V^1/V^0]$.
The differential acts by translations, with cokernel $\Ext^1(E_2,E_1)$
and kernel $\Hom(E_2,E_1)$ on each fibre. Thus the relative dimension
is $dpq$ even when these two dimensions jump. Adding the dimension
of the base stack $\fB_p\times\fB_q$ gives
\[
 \dim\mathfrak{E}_{p,q}=d(p^2+q^2)+dpq=dr^2-dpq.
\]
Forgetting the subbundle is representable by a relative Quot locus.
Rigidifying simultaneous scalars adds $1$ to both dimensions, and
fixing the total determinant subtracts $g$ from both, since tensoring
the whole extension diagram trivializes the determinant map after
the base change~\eqref{eq:etale-det}. The image for this split
therefore has codimension at least $dpq$ in $\cX$.

The strictly semistable locus is the union over the finitely many
allowed splits. It is empty if there are none. Otherwise its
codimension is at least the minimum of $dpq$ over these splits.
Outside the smooth exception this minimum is at least $2$, since
$pq\ge r-1$ and $d=1$, $r=2$ would require $e$ even for a split.
Thus the irreducible stable open is dense in the smooth equidimensional
stack $\cX$, proving irreducibility. On any smooth atlas $P\to\cX$, the
preimage of $\cX\setminus\cX^{\mathrm{s}}$ therefore has codimension at least
$2$. By Hartogs's lemma, the generic isomorphism
$\pi^*\omega_X|_{\cX^{\mathrm{s}}}\xrightarrow{\sim}\omega_{\cX}|_{\cX^{\mathrm{s}}}$
and its inverse extend uniquely across $P$ and descend to a global isomorphism
$\pi^*\omega_X\simeq\omega_{\cX}$.
\end{proof}

\begin{remark}[Determinant conventions and alternative normalization]\label{rem:det-conv}
In the rigidified fibre $\cX$ over $L\in\Pic^e(C)$, the stabilizer of $E$ is
$\Aut(E)/\Gm$, and in the unrigidified fibre over $L\in\Pic^e(C)$ it is
$\Aut(E)$. For a family $E$ on $C\times S$ the Picard variety condition
allows $\det E\simeq\mathrm{pr}_C^*L\otimes\mathrm{pr}_S^*D_S$ for a line
bundle $D_S$ on $S$, with no chosen isomorphism.
Fixing a specific trivialization $\det E\xrightarrow{\sim}L$ instead
yields stabilizer $\ker(\det)$, which maps onto $\Aut(E)/\Gm$ with kernel
$\mu_r$. For example, $\operatorname{diag}(1,-1)$ on $\cO_C^{\oplus 2}$ defines
a projective involution whose lifts to $\SL_2$ have order $4$.

One can also cross-check the fixed-determinant normalization from the
varying-determinant comparison by restricting arcs on $U(r,e)$ to those centred
over $L$: by formal \'etaleness of~\eqref{eq:etale-det}, such arcs lift uniquely
to $\SU(r,L)\times J$ with $J$-centre at $0$, contributing $t^{-g}$ in
normalized volume. On inertia, $\mu_N$ acts trivially on the $g$ tangent
directions of $\Pic^e(C)$, contributing $g$ to the weight $w$ and hence the
same factor $t^{-g}$, with no deck degree entering.
\end{remark}

\subsection{Inertia stack descent, stabilizer weights, and scalar rigidification}\label{subsec:inertia-descent}

Fix $N\ge 1$ and put $\Gamma_N=\Z/N\Z$. Let $\cY_N$ be the stack of
$\Gamma_N$-graded semistable vector bundles $E=\bigoplus_{i\in\Gamma_N} E_i$ of
total rank $r$ and total degree $e$ (with $\bigotimes_i\det E_i$ representing
$L$ in the Picard variety when $\delta=1$), where each nonzero summand $E_i$ has slope $\lambda=e/r$ and
morphisms are $\Gamma_N$-graded isomorphisms. Thus
\[
 \cY_N = \bigsqcup_{\mathbf{R}} \cY_{\mathbf{R}},
\]
indexed by tuples $\mathbf{R}=(R_i)_{i\in\Gamma_N}$ with $R_i\in\Z_{\ge 0}$,
$R_i\lambda\in\Z$, and $\sum_{i\in\Gamma_N} R_i=r$; each $\cY_{\mathbf{R}}$ is
$\prod_{i:R_i>0}\fB(R_i,R_i\lambda)$ when $\delta=0$, or its total-determinant
fibre over $L$ when $\delta=1$ (smooth by~\eqref{eq:etale-det}). Let
$\cY_N^{\mathrm{rig}}$ be the rigidification of $\cY_N$ by the diagonal $\Gm$
of simultaneous scalar automorphisms on all $E_i$. The finite cyclic group
$\Gamma_N$ acts on $\cY_N$ and $\cY_N^{\mathrm{rig}}$ by index translation
$(k\cdot E)_i=E_{i+k}$.

\begin{lemma}[Inertia equivalence and tangent weights]\label{lem:inertia-desc}
There is an equivalence of algebraic stacks
\[
 \Hom(B\mu_N,\cX) \simeq [\cY_N^{\mathrm{rig}}/\Gamma_N].
\]
On a component corresponding to a rank tuple $\mathbf{R}=(R_i)_{i\in\Gamma_N}$,
the weight $w$ of the $\mu_N$-action on $T_{\cX}$ equals $D-b(\mathbf{R})$,
where
\[
 b(\mathbf{R}) = \frac{d}{2}\Bigl(r^2 - \sum_{i\in\Gamma_N} R_i^2\Bigr).
\]
Consequently, Theorem~\ref{prop:glvol} multiplied by $t^D$ reads
\begin{equation*}\label{eq:A1}
 \Est(X) = \CT_N \sum_{Z} t^{b(Z)} E_c(Z), \tag{A1}
\end{equation*}
where $Z$ runs over the components of $[\cY_N^{\mathrm{rig}}/\Gamma_N]$.
\end{lemma}

\begin{proof}
Define $\Phi\colon[\cY_N^{\mathrm{rig}}/\Gamma_N]\to\Hom(B\mu_N,\cX)$ by
letting $\xi\in\mu_N$ act on $E_i$ as $\xi^i\mathrm{id}_{E_i}$. Shifting the
grading by $k\in\Gamma_N$ multiplies the $\mu_N$-action by the common scalar
character $\xi^{-k}$, which is trivial in $\cX$. Given two graded bundles
$E,E'\in\cY_N(S)$, an isomorphism $\Phi(E)\xrightarrow{\sim}\Phi(E')$ in
$\Hom(B\mu_N,\cX)(S)$ is locally represented by a bundle isomorphism
$\alpha\colon E\xrightarrow{\sim}E'$ (unique up to $\Gm(S)$) satisfying
$\alpha\rho_E(\xi)\alpha^{-1}=\chi(\xi)\rho_{E'}(\xi)$ for a character
$\chi\colon\mu_N\to\Gm$, uniquely determined as $\chi(\xi)=\xi^k$ for a
locally constant $k\in\Gamma_N$ (since $E'\ne 0$); this is precisely a
$\Gamma_N$-graded isomorphism $k\cdot E\xrightarrow{\sim}E'$ modulo $\Gm$.
For essential surjectivity, fix a generator $\zeta$ of $\mu_N(\C)$ and let
$(\overline{E},\bar\rho)\in\Hom(B\mu_N,\cX)(S)$. \'Etale-locally on $S$, lift
$\overline{E}$ along the smooth $\Gm$-gerbe $\fB(r,e)\to\fB(r,e)^{\mathrm{rig}}$
(or its fibre over $L$ when $\delta=1$) to a bundle $E$ on $C\times S$ and lift
$\bar\rho(\zeta)$ to
$g\in\Aut(E)(S)$, so $g^N=c\,\mathrm{id}_E$ for $c\in\Gm(S)$. Over
the finite \'etale Kummer cover $S'=S[c^{1/N}]\to S$, the rescaled
automorphism $\tilde g=c^{-1/N}g$ has $\tilde g^N=\mathrm{id}$ and splits
$E_{S'}=\bigoplus_{i\in\Gamma_N}E_i$ into $\zeta^i$-eigenspaces. Since each
nonzero $E_i$ is a direct summand of the semistable bundle $E$, it is
semistable of the same slope $\lambda$. Hence $\Phi$ is an equivalence.

At $E=\bigoplus_{i\in\Gamma_N}E_i$, the virtual $\mu_N$-representation
$T_{\cX,E}$ is
\[
 T_{\cX,E} = \bigoplus_{i,j\in\Gamma_N}
 \bigl(\Ext^1(E_i,E_j)-\Hom(E_i,E_j)\bigr) + \mathbf{1} - \delta g\cdot\mathbf{1},
\]
where $\mathbf{1}$ is the trivial character (adding $1$ from rigidification and
subtracting $\delta g$ from the split trace map $\Tr\colon\Ext^1(E,E)\to H^1(C,\cO_C)$).
On $\mathcal{H}om(E_i,E_j)=E_i^\vee\otimes E_j$, $\xi\in\mu_N$ acts by
$\xi^{j-i}$, and Riemann--Roch at common slope gives virtual multiplicity
$-\chi(E_i^\vee\otimes E_j)=dR_iR_j$. The fixed summands ($i=j$, character
weight $1$) contribute $D'=d\sum_i R_i^2+1-\delta g$; opposite moving pairs
$(i,j),(j,i)$ ($i\ne j$) have weights summing to $1$ and contribute
$b(\mathbf{R})=\frac{1}{2}\sum_{i\ne j}dR_iR_j=\frac{d}{2}(r^2-\sum_i R_i^2)$.
Thus $w=D'+b(\mathbf{R})=D-b(\mathbf{R})$, and multiplying~\eqref{eq:glvol} by
$t^D$ gives~\eqref{eq:A1}.
\end{proof}

Next we relate $E_c([\cY_{\mathbf{R}}^{\mathrm{rig}}/\Gamma_{\mathbf{R}}])$
directly to equivariant traces on Quot presentations. For each allowed rank
$k>0$ ($k\lambda\in\Z$), fix once and for all a smooth Quot presentation
$\fB(k,k\lambda)\simeq[Q_k/G_k]$ with $G_k=\GL_{m_k}$, using the \emph{same}
presentation for all copies of rank $k$. For a tuple $\mathbf{R}$, let
$P_{\mathbf{R}}$ be $\prod_{i:R_i>0} Q_{R_i}$ (when $\delta=0$) or its smooth
total-determinant fibre over $L$ (when $\delta=1$), acted on by
$G_{\mathbf{R}}=\prod_{i:R_i>0} G_{R_i}$, so that
$\cY_{\mathbf{R}}\simeq[P_{\mathbf{R}}/G_{\mathbf{R}}]$ and
$\cY_{\mathbf{R}}^{\mathrm{rig}}\simeq[P_{\mathbf{R}}/\overline{G}_{\mathbf{R}}]$,
where $\overline{G}_{\mathbf{R}}:=G_{\mathbf{R}}/\Gm^{\mathrm{diag}}$. Let
$\Gamma_{\mathbf{R}}\subseteq\Gamma_N$ be the stabilizer of $\mathbf{R}$,
acting by permuting identical factors of $P_{\mathbf{R}}$ and $G_{\mathbf{R}}$.
For any automorphism $\sigma$ of a variety $Y$, write $E_{c,\sigma}(Y)$ for the
alternating Hodge--Deligne trace of $\sigma^*$ on $H^*_c(Y,\Q)$.

\begin{lemma}[Rigidification and torsor trace formula]\label{lem:torsor-trace}
For every rank tuple $\mathbf{R}$ and every $\sigma\in\Gamma_{\mathbf{R}}$,
we have $E_{c,\sigma}(G_{\mathbf{R}})=(t-1)E_{c,\sigma}(\overline{G}_{\mathbf{R}})\ne 0$,
and
\begin{equation}\label{eq:torsor-trace}
 E_c\!\left([\cY_{\mathbf{R}}^{\mathrm{rig}}/\Gamma_{\mathbf{R}}]\right)
 = \frac{t-1}{|\Gamma_{\mathbf{R}}|}
   \sum_{\sigma\in\Gamma_{\mathbf{R}}}
   \frac{E_{c,\sigma}(P_{\mathbf{R}})}{E_{c,\sigma}(G_{\mathbf{R}})}.
\end{equation}
\end{lemma}

\begin{proof}
Put $P=P_{\mathbf{R}}$, $G'=G_{\mathbf{R}}$,
$\overline{G'}=\overline{G}_{\mathbf{R}}$, and $\Gamma'=\Gamma_{\mathbf{R}}$.
First define the homomorphism $\chi\colon G'\to\Gm$ by
$\chi((g_i))=\prod_{i:R_i>0}\det(g_i)$. Then $\chi$ is $\Gamma'$-invariant, and
its restriction to $\Gm^{\mathrm{diag}}\subset G'$ is $z\mapsto z^{M'}$ where
$M'=\sum_{i:R_i>0}m_{R_i}>0$. Hence $g\mapsto(\bar g,\chi(g))$ is a
$\Gamma'$-equivariant finite \'etale isogeny
$G'\to\overline{G'}\times\Gm$ whose kernel $\mu_{M'}\subset\Gm^{\mathrm{diag}}$
lies inside the connected group $G'$, hence acts trivially on $H^*_c(G',\Q)$.
Therefore $H^*_c(G',\Q)\simeq H^*_c(\overline{G'},\Q)\otimes H^*_c(\Gm,\Q)$
as $\Gamma'$-equivariant mixed Hodge structures (with trivial $\Gamma'$-action
on $\Gm$). Taking the alternating trace of $\sigma\in\Gamma'$ gives
$E_{c,\sigma}(G')=(t-1)E_{c,\sigma}(\overline{G'})$. If $\sigma$ decomposes the
indices with $R_i>0$ into cycles of lengths $\ell_c$ and ranks $k_c$, the
graded tensor trace yields $E_{c,\sigma}(G')=\prod_c E_c(G_{k_c};u^{\ell_c},v^{\ell_c})\ne 0$,
so $E_{c,\sigma}(\overline{G'})\ne 0$.

Now form the reductive linear algebraic group $H'=\overline{G'}\rtimes\Gamma'$
(where $\sigma g\sigma^{-1}=\sigma(g)$ for $\sigma\in\Gamma'$ and
$g\in\overline{G'}$), acting on the right on $P$ via
$p\cdot(g,\sigma)=\sigma^{-1}(p\cdot g)$, and embed
$H'\hookrightarrow\GL_{M_0}$ as a closed subgroup. Let $H'$ act on the right on
$P\times\GL_{M_0}$ by $(p,M)\cdot h=(p\cdot h,h^{-1}M)$, commuting with right
multiplication by $\GL_{M_0}$. To construct the quotients as schemes, choose a
$\Gamma'$-invariant ample line bundle on $\prod_{i:R_i>0}U(R_i,R_i\lambda)$
(taking the same ample bundle on every copy of $U(k,k\lambda)$) and cover
$\prod_{i:R_i>0}U(R_i,R_i\lambda)$ by $\Gamma'$-invariant affine opens; since
each good GIT quotient $Q_k\to U(k,k\lambda)$ is affine and $P$ is closed in
$\prod_{i:R_i>0}Q_{R_i}$, their preimages in $P$ form an $H'$-invariant affine
open cover $\{W_\alpha\}$ of $P$.
As in Lemma~\ref{lem:frame-geom}, for each $W_\alpha$ the affine GIT quotients
$(W_\alpha\times\GL_{M_0})/\overline{G'}$ and $(W_\alpha\times\GL_{M_0})/H'$
are smooth affine \'etale-locally trivial $W_\alpha$-bundles over the smooth
affine bases $\overline{G'}\backslash\GL_{M_0}$ and $H'\backslash\GL_{M_0}$,
respectively (again identified with the opposite coset spaces by inversion). Gluing over
$\{W_\alpha\}$ yields smooth separated schemes
$Y:=(P\times\GL_{M_0})/\overline{G'}$ and
$\widetilde P:=(P\times\GL_{M_0})/H'=Y/\Gamma'$. Thus
$[\cY_{\mathbf{R}}^{\mathrm{rig}}/\Gamma']\simeq[P/H']\simeq[\widetilde P/\GL_{M_0}]$,
the projection $\pi\colon P\times\GL_{M_0}\to Y$ is an \'etale-locally trivial
$\overline{G'}$-torsor, and $\widetilde P=Y/\Gamma'$ is a free quotient by the
finite group $\Gamma'$.

The residual left $\Gamma'$-action on $P\times\GL_{M_0}$ is
$\sigma\cdot(p,M)=(p,M)\cdot\sigma^{-1}=(\sigma(p),\sigma M)$, which satisfies
$\sigma\cdot((p,M)\cdot g)=(\sigma\cdot(p,M))\cdot(\sigma g\sigma^{-1})$ for
$g\in\overline{G'}$. Because $\overline{G'}$ is connected, translations by
$\overline{G'}$ act trivially on $H^*_c(\overline{G'},\Q)$, and because $Y$ is
smooth (say of dimension $d_Y$), each shifted higher direct image
$(R^q\pi_!\Q_{P\times\GL_{M_0}})[d_Y]\simeq\Q_Y[d_Y]\otimes H^q_c(\overline{G'},\Q)$
is canonically a constant $\Gamma'$-equivariant mixed Hodge module on $Y$ (with
$\sigma\in\Gamma'$ acting on $\overline{G'}$ by conjugation
$g\mapsto\sigma g\sigma^{-1}=\sigma(g)$). Consequently, Saito's perverse Leray
spectral sequence in $D^b(\mathrm{MHM})$~\cite{Saito} coincides with the
classical compactly supported Leray spectral sequence for $\pi$, giving
$E_2^{p,q}=H^p_c(Y,\Q)\otimes H^q_c(\overline{G'},\Q)$ in $\Gamma'$-equivariant
mixed Hodge structures. Taking alternating traces gives
$E_{c,\sigma}(P\times\GL_{M_0})=E_{c,\sigma}(Y)\,E_{c,\sigma}(\overline{G'})$.
On the $\GL_{M_0}$-factor, $\sigma\in H'\subset\GL_{M_0}$ acts by left translation in
the connected group $\GL_{M_0}$, hence trivially on $H^*_c(\GL_{M_0},\Q)$, so
$E_{c,\sigma}(P\times\GL_{M_0})=E_{c,\sigma}(P)\,E_c(\GL_{M_0})$. By the
presentation independence noted in Section~\ref{sec:glvol} (comparing global
$\GL_{M_0}$-quotients with the local $[P_\nu^\rho/C_\rho]$ presentations on
each chart of Theorem~\ref{prop:glvol}), $E_c([\widetilde P/\GL_{M_0}])$ equals
the invariant $E_c([\cY_{\mathbf{R}}^{\mathrm{rig}}/\Gamma'])$ appearing
in~\eqref{eq:A1}. Dividing by $E_{c,\sigma}(\overline{G'})\,E_c(\GL_{M_0})$ and
averaging over the free $\Gamma'$-quotient $\widetilde P=Y/\Gamma'$ yields
\[
 E_c([\widetilde P/\GL_{M_0}])
 = \frac{E_c(\widetilde P)}{E_c(\GL_{M_0})}
 = \frac{1}{|\Gamma'|}\sum_{\sigma\in\Gamma'}\frac{E_{c,\sigma}(Y)}{E_c(\GL_{M_0})}
 = \frac{1}{|\Gamma'|}\sum_{\sigma\in\Gamma'}\frac{E_{c,\sigma}(P)}{E_{c,\sigma}(\overline{G'})}
 = \frac{t-1}{|\Gamma'|}\sum_{\sigma\in\Gamma'}\frac{E_{c,\sigma}(P)}{E_{c,\sigma}(G')},
\]
proving~\eqref{eq:torsor-trace}.
\end{proof}

\subsection{Relative Adams operations and Hall parity}\label{subsec:adams-hall}

Include $U_0=\mathrm{pt}$ as the rank-zero unit. In this subsection
all positive rank indices $k$ satisfy $k\lambda\in\Z$.
Work in the rank-completed localized rational Grothendieck ring
$\widehat K$ of mixed Hodge modules~\cite{Saito} over $\coprod_{k\ge 0} U_k$,
with convolution product $M\star N:=\oplus_!(M\boxtimes N)$ given by exterior
product and pushforward along direct sum $\oplus\colon U_{k_1}\times U_{k_2}\to U_{k_1+k_2}$.
Each morphism $\oplus$ is finite: it is projective, and over any polystable
bundle there are only finitely many ways to group its stable summands into two
sub-multisets of ranks $k_1$ and $k_2$.

In $\widehat K$, let $\LL=[\Q(-1)[-2]]$ be the Lefschetz class (realizing to
$t=uv$), adjoin the formal cohomological-degree-one half-Tate class
$\LL^{1/2}=[\Q(-1/2)[-1]]$ (realizing to $-t^{1/2}$), and set
\[
 y := -\LL^{1/2},
\]
so that $y^2=\LL$ and $y$ realizes to $+t^{1/2}$. Invert $\LL$ and
$\LL^n-1$ ($n\ge 1$), and define the stack and IC classes
\[
 B_k := \frac{[(Q_k\to U_k)_!\Q_{Q_k}]}{[G_k]},\qquad
 I_k := [\IC^0_{U_k}],\qquad
 F := 1 + \sum_{k>0} y^{-dk^2} B_k,
\]
where the sum runs over allowed ranks $k>0$ with $k\lambda\in\Z$, and $[G_k]$
is the scalar class of $G_k$ over a point.

Because each direct-sum morphism $\oplus$ is finite, the convolution product
$\star=\oplus_!(-\boxtimes -)$ is $t$-exact on $D^b(\mathrm{MHM}(\coprod_k U_k))$
(preserving the abelian heart $\mathrm{MHM}(\coprod_k U_k)$ with the derived
Koszul symmetry constraint). By Mozgovoy--Reineke~\cite[Theorems~3.1 and~3.4,
Remark~3.5]{MR}, the $\lambda$-ring structure on the Karoubian symmetric
monoidal abelian category $\mathrm{MHM}(\coprod_k U_k)$ descends via the
canonical isomorphism
$K_0(\mathrm{MHM}(\coprod_k U_k))\xrightarrow{\sim} K_0(D^b(\mathrm{MHM}(\coprod_k U_k)))$
to Adams operations $\Psi_j$ ($j\ge 1$) on $\widehat K$ satisfying
$\Psi_j\circ\Psi_m=\Psi_{jm}$ and multiplying rank by $j$. Moreover, for any
bounded complex $M\in D^b(\mathrm{MHM}(\coprod_k U_k))$, $t$-exactness makes
${}^p\mathcal{H}^*$ symmetric monoidal, so
$[\mathbb{S}_\mu(M)]=[\mathbb{S}_\mu(\bigoplus_i{}^p\mathcal{H}^i(M)[-i])]$ in
$K_0$; in the $j$-cycle trace class
$\sum_\mu\chi^\mu((j))[\mathbb{S}_\mu(M)]$ on $M^{\star j}$, all non-diagonal
tuples of perverse degrees are cyclically permuted without fixed terms and
cancel, while each diagonal term $({}^p\mathcal{H}^i(M)[-i])^{\star j}$ carries
Koszul sign $(-1)^{(j-1)i}$ and shift sign $(-1)^{ji}$ (product $(-1)^i$),
yielding $\sum_\mu\chi^\mu((j))[\mathbb{S}_\mu(M)]=\Psi_j[M]$.
Since $\LL^{1/2}$ sits in odd cohomological degree $1$, the $j$-cycle acts on
$(\LL^{1/2})^{\otimes j}$ with Koszul sign $(-1)^{j-1}$, giving
$\Psi_j(\LL^{1/2})=(-1)^{j-1}(\LL^{1/2})^j$ and therefore
\begin{equation}\label{eq:psi-y}
 \Psi_j(y) = -\Psi_j(\LL^{1/2}) = (-1)^j(-y)^j = y^j,\qquad
 \Psi_j(\LL)=\LL^j.
\end{equation}
Define the \emph{linear} realization map $\cC_X$ on $\widehat K$ by extracting
the rank-$r$ component, pulling back along $i_X\colon X\hookrightarrow U_r$,
and taking the compactly supported alternating Hodge--Deligne polynomial
(evaluating $y\mapsto +t^{1/2}$). For $X=U_r$ this pullback is the
identity. For $X=\SU(r,L)$ it restricts a product to the locus
$\bigotimes_i\det E_i\simeq L$. This is why $\cC_X$ must be applied
\emph{after} convolution and the Adams operations. Restricting each
factor separately would discard the determinant directions measured
in Lemma~\ref{lem:traces}.

\begin{lemma}[Cyclic trace with a total determinant condition]\label{lem:A2}
Let $\varphi$ denote Euler's totient function. For every $N\ge 1$, the
pre-constant-term sum on the right-hand side of~\eqref{eq:A1} equals
\begin{equation*}\label{eq:A2}
 (t-1)\,t^{dr^2/2}\,
 \cC_X\!\left(\frac{1}{N}\sum_{j\mid N}\varphi(j)\,(\Psi_j F)^{N/j}\right).
 \tag{A2}
\end{equation*}
\end{lemma}

\begin{proof}
Group the rank tuples $\mathbf{R}$ into $\Gamma_N$-orbits $\mathcal{O}$. For an
orbit $\mathcal{O}$ with representative $\mathbf{R}$ and stabilizer
$\Gamma_{\mathbf{R}}$, the component of $[\cY_N^{\mathrm{rig}}/\Gamma_N]$
indexed by $\mathcal{O}$ is $[\cY_{\mathbf{R}}^{\mathrm{rig}}/\Gamma_{\mathbf{R}}]$,
with $\Gamma_N$-invariant weight shift $b(\mathbf{R})=\frac{d}{2}(r^2-\sum_i R_i^2)$.
Since $|\mathcal{O}|=N/|\Gamma_{\mathbf{R}}|$, Lemma~\ref{lem:torsor-trace}
summed over all orbits gives
\[
 \sum_Z t^{b(Z)}E_c(Z)
 = (t-1)\,t^{dr^2/2}\cdot\frac{1}{N}\sum_{\sigma\in\Gamma_N}
   \sum_{\substack{\mathbf{R}:\,\sigma(\mathbf{R})=\mathbf{R}\\ \sum R_i=r}}
   \Bigl(\prod_{i\in\Gamma_N} t^{-dR_i^2/2}\Bigr)
   \frac{E_{c,\sigma}(P_{\mathbf{R}})}{E_{c,\sigma}(G_{\mathbf{R}})}.
\]
Fix $\sigma\in\Gamma_N$ of order $j\mid N$ (there are $\varphi(j)$ such
elements). Then $\sigma$ partitions $\Gamma_N$ into $N/j$ orbits of length $j$,
so a $\sigma$-invariant tuple $\mathbf{R}$ assigns a rank $k_s\ge 0$ with $k_s\lambda\in\Z$
to each orbit $s=1,\dots,N/j$ with $\sum_{s=1}^{N/j} jk_s=r$. The scalar factor
is $\prod_{s=1}^{N/j} t^{-jdk_s^2/2}=\prod_{s=1}^{N/j}(y^j)^{-dk_s^2}|_{y=t^{1/2}}$.
Write $\pi_k\colon Q_k\to U_k$ (with $Q_0=U_0=\mathrm{pt}$, $G_0=\{1\}$) and
$M_k=(\pi_k)_!\Q_{Q_k}$. By the K\"unneth formula and base change for compactly
supported direct image along the Cartesian pullback $P_{\mathbf{R}}$ of
$i_X\colon X\hookrightarrow U_r$ via $\oplus\circ\prod\pi_{k_s}^j$, we have
\[
 H^*_c(P_{\mathbf{R}},\Q) \simeq
 H^*_c\!\left(X,\; i_X^*\bigl(M_{k_1}^{\star j}\star\cdots\star M_{k_{N/j}}^{\star j}\bigr)\right),
\]
compatibly with $\sigma$ acting as an independent $j$-cycle on each $M_{k_s}^{\star j}$.
Decompose each $M_{k_s}^{\star j}$ into $S_j$-isotypic summands
$\bigoplus_\mu\mathbb{S}_\mu(M_{k_s})\otimes V_\mu$. Apply
$R\Gamma_c(X,i_X^*(-))$ to the resulting split direct sum and take
alternating Hodge traces. Additivity on these summands gives
$E_{c,\sigma}(P_{\mathbf{R}})=\cC_X\bigl(\prod_{s=1}^{N/j}\Psi_j[M_{k_s}]\bigr)$.
Meanwhile, the graded tensor trace on $G_{\mathbf{R}}=\prod_s G_{k_s}^j$ gives
$E_{c,\sigma}(G_{\mathbf{R}})=\prod_s E_c(G_{k_s};u^j,v^j)$.
This is the Hodge realization of $\prod_s\Psi_j([G_{k_s}])$, the
denominator in the product of the $\Psi_j B_{k_s}$ for positive
$k_s$. Summing over all tuples
$(k_1,\dots,k_{N/j})$ with $\sum jk_s=r$ yields the rank-$r$ piece of
$(\Psi_j F)^{N/j}$, proving~\eqref{eq:A2}.
\end{proof}

\begin{lemma}[Hall logarithm and constant-term evaluation]\label{lem:A4}
In the rank-completed ring $\widehat K$,
\begin{equation*}\label{eq:A3}
 \log F = \sum_{\substack{k,m\ge 1\\ k\lambda\in\Z}}
 \frac{(-1)^{dk^2(m-1)}\,y^{-mdk^2}}{m(\LL^m-1)}\,\Psi_m I_k. \tag{A3}
\end{equation*}
Consequently, for $X=U(r,e)$ or $\SU(r,L)$,
\begin{equation*}\label{eq:A4}
 \Est(X) = \sum_{a\mid h}\frac{t^{b_{r,a}}}{[a]_t}\,\cC_X(\Psi_a I_{r/a}),
 \qquad h=\gcd(r_0,e),\quad b_{r,a}=d(r/a)^2\binom{a}{2}. \tag{A4}
\end{equation*}
\end{lemma}

\begin{proof}
We use the relative Hall identity of Mozgovoy--Reineke
\cite[arXiv v3, (62), Remark~5.5 and Corollary~5.8, (65)]{MR}.
The two identities are numbered (63) and (66) in the journal version.
For the operations see \cite[arXiv v3, Theorems~3.1 and~3.4, Remark~3.5,
(27), (38), (44)]{MR}. Working over $\coprod_k U_k$ retains the determinant
morphism, which would be lost in the absolute identity (74) of v3.
For $g\ge 2$, stable bundles exist in every
allowed rank $k>0$ and degree $k\lambda$, the Euler form at common slope is
symmetric, and $\dim U_k=dk^2+1$. In our notation $\LL^{1/2}=-y$, the pure
self-dual perverse IC class on $U_k$ is
$[\IC^0_{U_k}[dk^2+1]((dk^2+1)/2)]=(\LL^{1/2})^{-(dk^2+1)}I_k$. Dividing by
$\LL^{1/2}-\LL^{-1/2}=\LL^{-1/2}(\LL-1)$ yields
$(\LL^{1/2})^{-dk^2}I_k/(\LL-1)=(-y)^{-dk^2}I_k/(\LL-1)$. Thus their identity
reads
\[
 1 + \sum_{k>0}(-y)^{-dk^2}B_k
 = \Exp\!\left(\sum_{k>0}\frac{(-y)^{-dk^2}I_k}{\LL-1}\right),
 \qquad \log\Exp(A)=\sum_{m\ge 1}\frac{\Psi_m A}{m}.
\]
Taking the ordinary logarithm and using~\eqref{eq:psi-y} gives
\[
 \log\!\left(1+\sum_{k>0}(-1)^{dk^2}y^{-dk^2}B_k\right)
 = \sum_{k,m\ge 1}\frac{(-1)^{dk^2}y^{-mdk^2}}{m(\LL^m-1)}\,\Psi_m I_k.
\]
Because $k^2\equiv k\pmod 2$, the sign $(-1)^{dk^2}=(-1)^{dk}$ is multiplicative
in rank, so multiplying every rank-$s$ homogeneous element by $(-1)^{ds}$ is a
continuous $\Q$-algebra automorphism $\theta_d$ of $\widehat K$ commuting with
$\log$. Applying $\theta_d$ sends the left-hand side to $\log F$ and multiplies
the rank-$mk$ summand $\Psi_m I_k$ by $(-1)^{dmk}$, yielding total sign
$(-1)^{dk^2+dmk}=(-1)^{dk^2(m-1)}$, which proves~\eqref{eq:A3}.

Now substitute~\eqref{eq:A3} into~\eqref{eq:A2}. Since $\Psi_j$ is a continuous
$\Q$-algebra homomorphism, $(\Psi_j F)^{N/j}=\exp\bigl(\frac{N}{j}\Psi_j\log F\bigr)$,
so
\[
 \frac{1}{N}(\Psi_j F)^{N/j}
 = \frac{1}{N} + \frac{1}{j}\Psi_j\log F
   + \sum_{s\ge 2}\frac{N^{s-1}}{s!\,j^s}(\Psi_j\log F)^s.
\]
At rank $r>0$ the scalar $1/N$ contributes nothing.
Every term of $\Psi_j\log F$ has positive rank divisible by $j$,
so only $j\mid r$ and $s\le r/j$ can contribute. Restricting to
multiples of $\lcm(r,M)$ now fixes the index set without changing
the constant term of the polynomial from Theorem~\ref{prop:glvol}.
Each term with $s\ge2$ is divisible by $N$. Thus the rank-$r$
constant term of the average inside~\eqref{eq:A2} is precisely
$\sum_{j\mid r}\frac{\varphi(j)}{j}[\Psi_j\log F]_{\text{rank }r}$.
Substituting~\eqref{eq:A3} and using $\Psi_j\Psi_m=\Psi_{jm}$, put $a=jm$ and
$k=r/a$. The condition $k\lambda=e/a\in\Z$ enforces $a\mid\gcd(r,e)$; the scalar
ratio is $(t-1)/(t^a-1)=1/[a]_t$; and the power of $t$ is
$t^{dr^2/2}\cdot t^{-adk^2/2}=t^{dk^2\binom{a}{2}}=t^{b_{r,a}}$. Hence
\[
 \Est(X) = \sum_{a\mid\gcd(r,e)}
 \left(\frac{1}{a}\sum_{j\mid a}\varphi(j)(-1)^{dk^2(a/j-1)}\right)
 \frac{t^{b_{r,a}}}{[a]_t}\,\cC_X(\Psi_a I_k).
\]
Evaluate the parenthesis $S(a;d,k):=\frac{1}{a}\sum_{j\mid a}\varphi(j)(-1)^{dk^2(a/j-1)}$:
\begin{itemize}[leftmargin=2em]
\item If $dk$ is even or $a$ is odd, then $dk^2(a/j-1)$ is even for every
$j\mid a$, so $S(a;d,k)=\frac{1}{a}\sum_{j\mid a}\varphi(j)=1$.
\item If $dk$ is odd (i.e.\ $2\mid g$ and $2\nmid k$) and $a$ is even, write
$a=2^\nu m_0$ with $\nu\ge 1$ and $m_0$ odd. The divisors $j\mid a$ with $a/j$
odd are $j=2^\nu j_0$ ($j_0\mid m_0$), whose totient sum is
$\varphi(2^\nu)\sum_{j_0\mid m_0}\varphi(j_0)=2^{\nu-1}m_0=a/2$, cancelling the
remaining divisors of total weight $a-a/2=a/2$; hence $S(a;d,k)=0$.
\end{itemize}
In odd genus $d$ is even, so every $a\mid\gcd(r,e)$ survives.
The same holds for odd $r$, since every $a$ is then odd. When $g$
and $r$ are both even, cancellation occurs exactly when $a$ is even
and $k=r/a$ is odd, or equivalently when $a$ contains the full
$2$-part of $r$. The survivors in this case are exactly the divisors of
$\gcd(r/2,e)$. This proves~\eqref{eq:A4} with $r_0$ as in
Theorem~\ref{thm:Ares}.
\end{proof}

\begin{remark}[Comparison with the formal inertia limit]\label{rem:flw-limit}
Lemma~\ref{lem:A2} also explains the formal limit at $\infty$ of the inertia
generating series in~\cite[Corollary~5.1.5]{FLW}. Before taking $\CT_N$, the
proof of~\eqref{eq:A2} holds for every $N\ge 1$: the contribution of
translations of order $j\mid r$ is supported on multiples $N=jn$, where the
rank-$r$ expansion of $\frac{\varphi(j)}{jn}\exp(n\Psi_j\log F)$ is a
polynomial $P_j(n)$ in $n$. Setting $x=T^j$ and $\theta=x\frac{d}{dx}$, its
generating series is
\[
 \sum_{n\ge 1} P_j(n)x^n = P_j(\theta)\frac{x}{1-x}.
\]
Because $\frac{x}{1-x}=-1-x^{-1}-x^{-2}-\cdots$ at $x=\infty$ and every
positive power $\theta^s$ ($s\ge 1$) annihilates the constant term $-1$, the
negative limit at $T=\infty$ is precisely $P_j(0)$, reproducing $\CT_N$.

The changes of scalar lift, cyclic stabilizers, tangent weights and
logarithm have arithmetic counterparts in
\cite[\S5.5, Lemmas~5.16--5.20, (16) and Remark~6.7]{GWZ}.
There the gerbe phases lead to M\"obius coefficients. Here each rotation
of order $j$ enters with the same weight, giving the totient $\varphi(j)$
in~\eqref{eq:A2}.
\end{remark}

\subsection{Evaluation of both cyclic traces}\label{subsec:cyclic-traces}

\begin{lemma}[Varying- and fixed-determinant cyclic traces]\label{lem:traces}
For every divisor $a\mid h$ with $k=r/a$ and $L_a\in\Pic^{e/a}(C)$ satisfying
$L_a^{\otimes a}\simeq L$, we have
\begin{align}
 \cC_{U(r,e)}(\Psi_a I_k) &= \psi_a\IE\bigl(U(k,e/a)\bigr), \label{eq:trU}\\
 \cC_{\SU(r,L)}(\Psi_a I_k) &= [a]_u^g[a]_v^g\,\psi_a\IE\bigl(\SU(k,L_a)\bigr). \label{eq:trSU}
\end{align}
\end{lemma}

\begin{proof}
Let $\oplus\colon U_k^a\to U_r$ be the finite (hence proper) direct-sum
morphism, equipped with the $a$-cycle $\sigma$ permuting the $a$ factors
cyclically. Denote by $i_Y\colon Y=U_k^a\times_{U_r} X\hookrightarrow U_k^a$
the pullback of $i_X\colon X\hookrightarrow U_r$. Throughout this proof $\Tr$ on graded
cohomology denotes the bigraded alternating Hodge trace, with coefficient
of $u^pv^q$ equal to the sum over degrees $i$ of $(-1)^i$ times the trace
on the $(p,q)$-part of $\Gr^W_{p+q}H^i$. By proper base change,
\[
 \cC_X(\Psi_a I_k)
 = \Tr\!\left(\sigma\,\Big|\,H^*_c\!\bigl(Y,\; i_Y^*(\IC^0_{U_k})^{\boxtimes a}\bigr)\right).
\]
\emph{Varying determinant.} Here $Y=U_k^a$ and
$H^*_c(U_k^a,(\IC^0_{U_k})^{\boxtimes a})=IH^*(U_k)^{\otimes a}$.
In a homogeneous bigraded basis $\{v_\gamma\}$ of $IH^*(U_k)$ where $v_\gamma$
has cohomological degree $i_\gamma$ and Hodge bidegree $(p_\gamma,q_\gamma)$,
only diagonal tensors $v_\gamma^{\otimes a}$ contribute to the trace, with
alternating sign $(-1)^{ai_\gamma}$ and Koszul $a$-cycle sign
$(-1)^{(a-1)i_\gamma}$, whose product is $(-1)^{i_\gamma}$, and bidegree
$(ap_\gamma,aq_\gamma)$. This yields~\eqref{eq:trU}.

\emph{Fixed determinant.} In this case
\[
 Y=\Bigl\{(E_1,\dots,E_a)\in U_k^a:
                  \bigotimes_{i=1}^a\det E_i\simeq L\Bigr\}.
\]
Pulling back the total-determinant morphism $U_k^a\to\Pic^e(C)$ along the
finite \'etale map~\eqref{eq:etale-det} gives an $S_a$-equivariant isomorphism
$Y\times J\xrightarrow{\sim} U_k^a\times_{\Pic^e(C)} J$,
$((E_i),A)\mapsto((E_i\otimes A),A)$. Since pullback along a finite \'etale
morphism preserves $\IC^0$, restricting to $Y\times\{0\}$ identifies
$i_Y^*(\IC^0_{U_k})^{\boxtimes a}\simeq\IC^0_Y$ $S_a$-equivariantly, so
$\cC_{\SU(r,L)}(\Psi_a I_k)=\Tr(\sigma\mid IH^*(Y))$.

Put $K:=\ker(\text{mult}\colon J^a\to J)\simeq J^{a-1}$, and consider the
morphism
\[
 \pi_Y\colon K\times\SU(k,L_a)^a\longrightarrow Y,\qquad
 \bigl((A_1,\dots,A_a),(E_1,\dots,E_a)\bigr)\longmapsto
 (E_1\otimes A_1,\dots,E_a\otimes A_a).
\]
This is the pullback of the multiplication-by-$k$ isogeny $[k]\colon K\to K$
along $Y\to K$, $(E'_i)\mapsto(\det(E'_i)\otimes L_a^{-1})_i$, hence a finite
\'etale Galois cover with deck group $K[k]$ acting by
$\xi\cdot((A_i),(E_i))=((A_i\xi_i),(E_i\otimes\xi_i^{-1}))$ for
$\xi=(\xi_1,\dots,\xi_a)\in K[k]$ (so $\prod_{i=1}^a\xi_i=1$). The $a$-cycle
$\sigma$ lifts to the simultaneous cyclic shift $\tilde\sigma$ of the $a$
factors on $K\times\SU(k,L_a)^a$. By finite \'etale descent for $\IC^0$,
$IH^*(Y)\simeq\bigl(H^*(K)\otimes IH^*(\SU(k,L_a))^{\otimes a}\bigr)^{K[k]}$.
The lift $\tilde\sigma$ normalizes $K[k]$ by permuting its coordinates,
so it commutes with the averaging projector
$|K[k]|^{-1}\sum_{\xi\in K[k]}\xi$. Taking the trace after this
projection gives
\[
 \Tr\bigl(\sigma\mid IH^*(Y)\bigr)
 = \frac{1}{|K[k]|}\sum_{\xi\in K[k]}
   \Tr\bigl(\tilde\sigma\circ\xi\mid H^*(K)\bigr)\,
   \Tr\bigl(\tilde\sigma\circ\xi\mid IH^*(\SU(k,L_a))^{\otimes a}\bigr).
\]
On the first factor, translation by $\xi\in K[k]$ on the abelian variety $K$ is
homotopic to the identity and acts trivially on $H^*(K)$. Moreover,
$H^1(K)\simeq H^1(J)\otimes W$ where $W=\Q^a/\Q\cdot\mathbf{1}$ is the
permutation representation modulo its invariant line, on which
$\det(1-x\tilde\sigma\mid W)=(1-x^a)/(1-x)=[a]_x$. Since
$H^*(K)=\bigwedge^* H^1(K)$ with $H^{1,0}(K)\simeq W^{\oplus g}$ and
$H^{0,1}(K)\simeq W^{\oplus g}$ in odd degree $1$, we obtain
\[
 \Tr\bigl(\tilde\sigma\circ\xi\mid H^*(K)\bigr)
 = \det(1-u\tilde\sigma\mid W)^g\det(1-v\tilde\sigma\mid W)^g
 = [a]_u^g[a]_v^g.
\]
On the second factor, $T_\xi:=\tilde\sigma\circ\xi$ acts on $\SU(k,L_a)^a$ by
$T_\xi(E_1,\dots,E_a)=(E_2\otimes\xi_2^{-1},\dots,E_a\otimes\xi_a^{-1},E_1\otimes\xi_1^{-1})$.
Define the automorphism $S_\xi(E_1,\dots,E_a)=(E_1\otimes\eta_1,\dots,E_a\otimes\eta_a)$
of $\SU(k,L_a)^a$ by setting $\eta_1=1$ and
$\eta_i=(\xi_2\xi_3\cdots\xi_i)^{-1}\in J[k]$ for $2\le i\le a$. Then for
$1\le i\le a-1$ the $i$-th coordinate of $S_\xi\circ T_\xi\circ S_\xi^{-1}$ is
$E_{i+1}\otimes\eta_{i+1}^{-1}\xi_{i+1}^{-1}\eta_i=E_{i+1}$, and the $a$-th
coordinate is $E_1\otimes\eta_1^{-1}\xi_1^{-1}\eta_a=E_1\otimes(\xi_1\cdots\xi_a)^{-1}=E_1$
because $\prod_{i=1}^a\xi_i=1$. Thus $S_\xi\circ T_\xi\circ S_\xi^{-1}=\tilde\sigma$
as automorphisms of $\SU(k,L_a)^a$, so
\[
 \Tr\bigl(T_\xi\mid IH^*(\SU(k,L_a))^{\otimes a}\bigr)
 = \Tr\bigl(\tilde\sigma\mid IH^*(\SU(k,L_a))^{\otimes a}\bigr)
 = \psi_a\IE\bigl(\SU(k,L_a)\bigr)
\]
for every $\xi\in K[k]$. Averaging over $\xi\in K[k]$ gives~\eqref{eq:trSU}.
\end{proof}

Notice that the conjugacy in Lemma~\ref{lem:traces} requires only a single
cycle (for a general permutation the corresponding condition would be product
one around each cycle) and proves~\eqref{eq:trSU} directly without assuming
triviality of the $J[k]$-action on $IH^*(\SU(k,L_a))$~\cite{MS}.

\subsection{The reduced denominator in two variables}\label{subsec:poles}

\begin{proof}[Proof of Theorem~\ref{thm:Ares}]
The case $(r,g,e)=(2,2,\text{even})$ was already verified at the beginning of
\S\ref{subsec:frame-geom}. In all remaining cases, combining
the common expression~\eqref{eq:A4} with the two traces
\eqref{eq:trU} and~\eqref{eq:trSU} gives~\eqref{eq:EstU} and~\eqref{eq:EstSU}.

Since $[a]_t$ divides $[h]_t$ in $\Z[t]$ for every $a\mid h$, the product
$N_X(u,v):=[h]_t\,\Est(X)$ lies in $\Q[u,v]$, and $[h]_t|_{u=v=0}=1$. In
$\Q[t]$ we have the squarefree factorization $[h]_t=\prod_{1<j\mid h}\Phi_j(t)$
into cyclotomic polynomials. Each $\Phi_j(uv)$ ($j>1$) is irreducible in
$\Q[u,v]$: inverting $u$ and writing $v=u^{-1}t$, $\Phi_j(t)$ is monic and
irreducible in $\Q(u)[t]$, so any factorization in $\Q[u,v]$ has one factor of
the form $cu^m$ ($c\in\Q^\times,m\ge 0$); setting $v=0$ forces $m=0$ since
$\Phi_j(0)=1$.

Fix $j>1$ dividing $h$ and a primitive $j$-th root $\zeta$.
It suffices to show that the \emph{cleared numerator}
$N_X(u,\zeta u^{-1})$ is nonzero in $\Q(\zeta)[u^{\pm1}]$.
Here $u$ remains an indeterminate. For $a\mid h$, the geometric sum gives
\[
 \left.\frac{[h]_t}{[a]_t}\right|_{t=\zeta}
 =\sum_{s=0}^{h/a-1}\zeta^{as}
 =\begin{cases}h/a & j\mid a,\\ 0 & j\nmid a.\end{cases}
\]
The same parity condition that selected $a\mid h$ removes all phases.
Indeed $b_{r,a}/a=dk^2(a-1)/2$ is integral for odd $a$. For even $a$,
either $g$ is odd and $d$ is even, or $g$ is even and $a\mid r/2$
forces $k=r/a$ to be even. Thus $a\mid b_{r,a}$ in all cases.
For $j\mid a\mid h$ we obtain $\zeta^{b_{r,a}}=1$ and, putting
$z=u^a$, we have $v^a=z^{-1}$.

\emph{Varying determinant.} The specialized numerator is
\[
 N_{U(r,e)}(u,\zeta u^{-1})
 = \sum_{j\mid a\mid h}\frac{h}{a}\,\IE\bigl(U(k,e/a);u^a,u^{-a}\bigr).
\]
Because $U(k,e/a)$ is an irreducible projective variety, its intersection
cohomology $IH^m(U(k,e/a))$ is pure of weight $m$~\cite{Saito}, so the
constant Laurent coefficient $[u^0]\IE(U(k,e/a);u^a,u^{-a})$ comes solely from
diagonal Hodge classes $p=q$ (where $(-1)^{p+q}=+1$), giving
\[
 [u^0]\IE\bigl(U(k,e/a);u^a,u^{-a}\bigr)
 = \sum_{p\ge 0}h^{p,p}\bigl(IH^{2p}(U(k,e/a))\bigr)
 \ge h^{0,0}\bigl(IH^0(U(k,e/a))\bigr) = 1.
\]
Since $a=h$ occurs in the sum, $[u^0]N_{U(r,e)}(u,\zeta u^{-1})>0$, so
$\Phi_j(uv)$ does not divide $N_{U(r,e)}(u,v)$.

\emph{Fixed determinant.} To handle the extra Jacobian trace,
multiply $N_{\SU(r,L)}(u,\zeta u^{-1})$ by the nonzero Laurent
polynomial $(1-u)^g(1-\zeta u^{-1})^g$. Whenever $j\mid a$, $\zeta^a=1$ gives
$(1-u)[a]_u=1-z$ and $(1-\zeta u^{-1})[a]_{\zeta u^{-1}}=1-z^{-1}$, where
$z=u^a$. By projective purity of $IH^*(\SU(k,L_a))$ and the congruence
$p+q\equiv p-q\pmod 2$, each surviving intersection polynomial has the form
\[
 \IE\bigl(\SU(k,L_a);z,z^{-1}\bigr)
 = \sum_{\ell\in\Z}(-1)^\ell c_{a,\ell} z^\ell,\qquad
 c_{a,\ell} := \sum_{p-q=\ell} h^{p,q}\bigl(IH^{p+q}(\SU(k,L_a))\bigr)\ge 0.
\]
The contribution of $IH^0$ gives $c_{a,0}\ge 1$. For $k=1$ the space
$\SU(1,L_a)$ is a point, so $c_{a,0}=1$ and $c_{a,\ell}=0$ for $\ell\ne 0$.
Expanding
\[
 (1-z)^g(1-z^{-1})^g = (-1)^g z^{-g}(1-z)^{2g}
 = \sum_{\ell=-g}^{g}(-1)^\ell\binom{2g}{g+\ell}z^{-\ell}
\]
shows that the sign of the $z^{-\ell}$ coefficient agrees with the
sign $(-1)^\ell$ of the corresponding $z^\ell$ term of $\IE$.
Taking $[u^0]$, which is $[z^0]$ on each $a$-summand, yields
\[
 [u^0]\Bigl((1-u)^g(1-\zeta u^{-1})^g N_{\SU(r,L)}(u,\zeta u^{-1})\Bigr)
 = \sum_{j\mid a\mid h}\frac{h}{a}\sum_{|\ell|\le g}\binom{2g}{g+\ell}c_{a,\ell}
 \ge \binom{2g}{g} > 0,
\]
because $a=h$ occurs and every term is nonnegative. Thus
$N_{\SU(r,L)}(u,\zeta u^{-1})\ne 0$, so $\Phi_j(uv)$ does not cancel in this
case either. Hence $[h]_t$ is the exact reduced denominator in $\Q[u,v]$ for
both spaces. Each divisor $uv=\zeta$ above is a simple pole.

Finally, $h=\gcd(r_0,e)=1$ holds if and only if either $\gcd(r,e)=1$, or
$2\mid g$, $2\mid r$, and $\gcd(r/2,e)=1$ with $2\mid e$, which is equivalent
to $\gcd(r,e)=2$ with $g$ even and $r/2$ odd. Whenever $h=1$, only $a=1$
remains in~\eqref{eq:EstU}--\eqref{eq:EstSU}, giving $\Est=\IE$.
\end{proof}

\subsection{The Jacobian factor and low-rank comparisons}\label{subsec:comparison}

\paragraph{The Jacobian factor in every rank.}
Put $A=E_c(J)=(1-u)^g(1-v)^g$. We can now compare the two answers
using Maulik--Shen~\cite[Theorem~0.4]{MS}. For $a\mid h$, $k=r/a$,
the rank-$k$ version of~\eqref{eq:etale-det} identifies
\[
 IH^*(U(k,e/a))\simeq
 \bigl(H^*(J)\otimes IH^*(\SU(k,L_a))\bigr)^{J[k]}.
\]
Translations act trivially on $H^*(J)$, and the cited theorem gives
triviality on the second factor (immediate for $k=1$). Hence
$\IE(U(k,e/a))=A\,\IE(\SU(k,L_a))$. Since
$\psi_a A=A[a]_u^g[a]_v^g$, the two divisor sums agree term by term
after multiplication of the fixed-determinant sum by $A$,
\[
 \Est(U(r,e))=A\,\Est(\SU(r,L)).
\]
This comparison uses the Jacobian \emph{variety}. The direct trace
calculation in Lemma~\ref{lem:traces} used only conjugacy around
one cycle and did not require the triviality theorem.

\begin{remark}[Low ranks and the rank-two normalization]\label{rem:examples}
For $r=2$ and $e$ even, tensoring by a line bundle $T$ with
$T^{\otimes 2}\simeq L^{-1}$ reduces both calculations to degree zero,
with trivial determinant in the fixed case.
Theorem~\ref{thm:Ares} gives $\Est-\IE=0$ when $g$ is
even, while when $g\ge 3$ is odd,
\begin{align*}
 \Est(U(2,e)) - \IE(U(2,e))
 &= \frac{t^d(1-u^2)^g(1-v^2)^g}{1+t},\\
 \Est(\SU(2,L)) - \IE(\SU(2,L))
 &= \frac{t^d(1+u)^g(1+v)^g}{1+t}.
\end{align*}

For the rank-two comparison with $g\ge 3$, put
$R=E_c(\fB(2,0)^{\mathrm{rig}})$. The Picard \emph{stack} of degree
zero has realization $P=A/(t-1)$. The transposition on its square has trace
$P_2=\psi_2 A/(t^2-1)$, so the symmetric square contributes $(P^2+P_2)/2$.
Thus the first motivic identity in \cite[v1, Corollary~6.1.5]{FLW},
after Hodge realization and multiplication by $t^{4g-3}$, gives
\begin{align*}
 \Est(U(2,0))
 &= R+\tfrac12 t^d(t-1)(P_2-P^2)\\
 &= R+\frac{t^d}{2}\left(\frac{A^2}{1-t}+\frac{\psi_2 A}{1+t}\right).
\end{align*}
Here $t-1$ accounts for the diagonal scalar. In rank two the logarithm
on the left of~\eqref{eq:A3} realizes to
$t^{-2d}R/(t-1)-t^{-d}P^2/2$. Equating this with the rank-two terms on
the right gives
\[
 \IE(U(2,0))=R+\frac{t^d}{2}
 \left(\frac{A^2}{1-t}+(-1)^g\frac{\psi_2 A}{1+t}\right).
\]
Subtraction recovers the first difference above. The subsequent explicit
$\Est$ display in \cite[v1, Corollary~6.1.5]{FLW} is asymmetric in $u,v$
and gives $-1$ at $u=v=0$, whereas~\eqref{eq:EstU} gives $1$ by $IH^0$.

The comparison printed after the proof of that corollary uses $P$.
The all-rank calculation above gives the factor $A=(t-1)P$ for
the two coarse spaces. Put $C_1=(1-tu)^g(1-tv)^g$.
Substituting the stack expression
$R=A(C_1-t^d A)/((1-t)(1-t^2))$ from the proof of
\cite[v1, Corollary~6.1.5]{FLW} and dividing by $A$ yields
\[
 \Est(\SU(2,\cO_C))=
 \frac{C_1-t^{g+1}A}{(1-t)(1-t^2)}
 -\frac{t^d}{2}\left(\frac{A}{1-t}-\frac{(1+u)^g(1+v)^g}{1+t}\right),
\]
in agreement with Kiem--Li~\cite[Theorem~6.1 and Remark~6.2]{KL}.

In genus three $\Est(\SU(2,\cO_C))$ has denominator $1+t$.
Satriano--Usatine~\cite[Theorem~1.2]{SU} consider the product
$\SU(2,\cO_C)\times\PP^1$. The factor $E_c(\PP^1)=1+t$ cancels
the pole, and they find $h_{\mathrm{st}}^{2,5}=-1$ for the product.

At $(r,e)=(4,2)$, $r_0\in\{2,4\}$ is even in both
parities, so $h=2$ and the pole $1+t$ survives for all $g\ge 2$. At
$(r,e)=(6,2)$, $r_0=3$ in even genus ($h=1$, polynomial) while $r_0=6$ in odd
genus ($h=2$, denominator $1+t$). A further quotient by a nontrivial
subgroup of $J[r]$ requires a separate analysis of stabilizers.
\end{remark}

\paragraph{Disclosure of AI use.}
OpenAI Codex assisted with exposition, proof review and arithmetic
checks. Google Gemini also assisted with proof review.

\pdfbookmark[1]{References}{bib}

\end{document}